\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{spinink}{HTML}{006BA4}
\definecolor{spinfill}{HTML}{DCEBF5}
\definecolor{chargeink}{HTML}{5B3A82}
\definecolor{chargefill}{HTML}{EEE7F5}
\definecolor{accentink}{HTML}{D55E00}
\definecolor{accentfill}{HTML}{FBECE2}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Exact N\'eel and Pair Order-Parameter Distributions\\[0.14em]
  in the Strong-Coupling Half-Filled Square-Lattice Hubbard Model}
\newcommand{\pdfpapertitle}{Exact Neel and Pair Order-Parameter Distributions in the Strong-Coupling Half-Filled Square-Lattice Hubbard Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Neel order, pair condensation, uniform spectral distributions, spherical surface moments, and local correlation limits in the half-filled square-lattice Hubbard model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{hubbthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{hubbrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{hubbthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{hubbrem}

\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\Id}{\mathbf 1}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\TI}{\mathcal T}
\newcommand{\Unif}{\mathrm{Uniform}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.8pt}{18.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
On any finite periodic square torus of even side length \(\ell\) with uniform nearest-neighbor hopping \(t > 0\) and on-site interaction \(+U\) or \(-U\) (\(U > 0\)), the canonical half-filled ground state of the two-dimensional Fermi--Hubbard model is a unique singlet whose mean staggered magnetization (for \(+U\)) and \(s\)-wave pair or staggered charge amplitude (for \(-U\)) vanish identically. How continuous symmetry breaking nevertheless emerges from finite-volume singlets is encoded in the full probability distribution of the macroscopic order parameter. Here we determine these limiting distributions exactly, together with the ground-state expectations of all fixed ordered products of macroscopic spin or pseudospin components and all fixed-site local spin and checkerboard-signed pair correlation words, along every joint strong-coupling thermodynamic limit \(\ell \to \infty\), \(t/U \to 0^+\) with no restriction on the relative rate, going well beyond the perturbative regime \(\ell t/U \to 0^+\). Minimizing the canonical half-filled Hamiltonian without symmetry or spin-balance constraints, we prove that along any fixed unit axis both the repulsive staggered magnetization and the attractive pseudospin (combining uniform \(s\)-wave pairing with half the staggered charge) converge weakly in spectral measure to the flat distribution \(\Unif[-R, R]\), the projection of a classical macro-spin uniformly distributed over the sphere \(S^2_R\) of radius \(R > 0\), while the staggered charge converges weakly to \(\Unif[-2R, 2R]\). Consequently, the repulsive squared staggered magnetization and attractive pair density converge to \(R^2 \ge 81/10000\) and \(2R^2/3 \ge 54/10000\), all odd moments vanish, all \(2k\)-th moments converge to \(R^{2k}/(2k+1)\) (and \((2R)^{2k}/(2k+1)\) for staggered charge), and the Binder fourth-to-squared-second moment ratio approaches the universal \(R\)-independent value \(9/5\). Although distinct components fail to commute at every finite volume, the ground-state expectation of every fixed ordered product of staggered magnetization or pseudospin components converges to the corresponding normalized surface integral over \(S^2_R\). The collapse onto a single sharp radius \(R\) rests on proving that the two-dimensional spin-\(1/2\) Heisenberg antiferromagnet admits a unique translation-invariant isotropic energy-density minimizer (without restricting to periodic-torus limits), whose single-component Bragg weight at \((\pi, \pi)\) equals \(R^2/3\); the ground-state expectation of every fixed-site local spin ladder word on the repulsive side, and of the corresponding checkerboard-signed pair word on the attractive side, converges directly to this unique state. Both iterated lower and upper limit orders agree for the squared staggered magnetization and pair density (with an ordinary inner limit when \(t/U \to 0^+\) precedes \(\ell \to \infty\)), whereas the existence of a thermodynamic limit at a fixed positive ratio \(t/U > 0\) remains outside the scope of these results. All theorems are formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The two-dimensional Fermi--Hubbard model~\cite{Hubbard1963} on the square lattice is the central microscopic model of strongly correlated electrons~\cite{Arovas2022}. At half filling, canonical strong-coupling Schrieffer--Wolff expansions~\cite{SchriefferWolff1966,Takahashi1977,MacDonald1988,DattaFernandezFrohlich1999,Bravyi2011} indicate that the repulsive model (\(U > 0\)) reduces at leading order in \(t/U\) to the spin-\(1/2\) antiferromagnetic Heisenberg model with superexchange \(4t^2/U\), supporting long-range N\'eel order at zero temperature in both the electronic~\cite{Hirsch1985} and spin~\cite{Sandvik1997,Chadha2026} models, while the partial particle--hole (Shiba) transformation~\cite{Shiba1972} maps the attractive model (\(U < 0\)) onto the same spin physics, where the particle--hole-symmetric centered Hamiltonian possesses an \(SO(4)\) symmetry uniting \(s\)-wave pairing and checkerboard charge-density-wave (CDW) order~\cite{Yang1989,YangZhang1990,Scalettar1989}.

Rigorous control of this picture faces two complementary challenges. First, on every finite even periodic square torus \(\Lambda_\ell\) of volume \(V = \ell^2\), Lieb's theorem~\cite{Lieb1989} (together with the partial particle--hole transformation~\cite{Shiba1972}) forces the unique canonical half-filled ground state to be a spin singlet on the repulsive side and a pseudospin singlet on the attractive side, so the expectation value of every staggered spin or pair component vanishes identically at finite volume. In Anderson's tower-of-states picture~\cite{Anderson1952,Koma1994,Tasaki2019}, continuous \(SU(2)\) symmetry breaking manifests itself not through a nonzero mean in the singlet ground state, but through the \emph{full probability distribution} of the macroscopic order parameter~\cite{TangHirsch1989}: if the staggered magnetization behaves classically as a vector uniformly distributed over the sphere \(S^2_R\) of radius \(R > 0\), then by Archimedes' hat-box theorem its projection onto any fixed unit axis must obey the flat law \(\Unif[-R, R]\)~\cite{Gerber2009}, with even moments \(R^{2k}/(2k+1)\) and universal Binder fourth-to-second moment ratio \(9/5\)~\cite{Binder1981}. Establishing this full distributional convergence rigorously requires more than a lower bound on the second moment \(q_\ell\): knowing only \(\liminf q_\ell > 0\) leaves open whether the order parameter concentrates on a single shell of fixed radius \(R\) or mixes sectors of distinct radii, and says nothing about higher moments, noncommuting products, or local correlation functions.

Second, transferring Heisenberg long-range order to the electronic Hamiltonian in the \emph{joint} limit \(\ell \to \infty\), \(t/U \to 0\) without constraining the relative rate between \(\ell\) and \(t/U\) is notoriously delicate. Standard Schrieffer--Wolff or variational comparisons accumulate charge-defect and boundary errors that scale with system size times \(t/U\), restricting direct comparisons to the narrow regime \(\ell t/U \to 0\) (or \(V t/U \to 0\)). Recently, Mishra and Senthilkumar~\cite{Mishra2026} introduced a multiscale product-measurement bootstrap comparing the half-filled Hubbard model to the Heisenberg antiferromagnet across arbitrary joint limits (and at sufficiently small fixed \(t/U > 0\)), while a certified bootstrap proof by Chadha et al.~\cite{Chadha2026} established N\'eel order in the two-dimensional spin-\(1/2\) Heisenberg antiferromagnet itself.

In this paper, we prove a complete, self-contained set of zero-temperature theorems for the half-filled square-lattice Fermi--Hubbard Hamiltonian with uniform nearest-neighbor hopping \(t > 0\) and on-site interaction \(\pm U\) (\(U > 0\)),
\begin{equation}\label{eq:intro-H}
  H_\ell(t, \pm U)
  = -t \sum_{i \in \Lambda_\ell} \sum_{a \in \{1,2\}} \sum_{s \in \{\uparrow,\downarrow\}}
      \bigl(c_{i,s}^\dagger c_{i+e_a,s} + c_{i+e_a,s}^\dagger c_{i,s}\bigr)
    \pm U \sum_{i \in \Lambda_\ell} n_{i\uparrow} n_{i\downarrow},
\end{equation}
minimized over the entire canonical half-filled subspace \(N_\uparrow + N_\downarrow = \ell^2\) in an arbitrary fermionic mode ordering. Combining an unconditional proof of uniqueness for the translation-invariant isotropic Heisenberg minimizer, a certified numerical floor \(R^2 \ge 81/10000\), a self-contained two-dimensional multiscale strong-coupling lower bound, and a mesoscopic window-variance transfer, we determine the exact limiting scalars, all moments, the weak limits of all single-axis spectral distributions, all ordered products of noncommuting macroscopic observables, and all fixed-site local spin and pair correlation words along every joint limit \(\ell \to \infty\), \(t/U \to 0\). Every theorem in this paper has been mechanically verified in Lean~4.36.0~\cite{Lean4,Mathlib}; Appendix~\ref{app:verification} records the formalization structure and declaration concordance.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (9.55,6.25);

  \fill[chargefill,fill opacity=0.75] (1.85,0.95) rectangle (8.85,2.988);

  \fill[spinfill,fill opacity=0.88] (3.60,0.95) rectangle (7.10,5.027);

  \draw[midgray!65,densely dotted,line width=0.55pt] (3.60,0.95) -- (3.60,5.48);
  \draw[midgray!65,densely dotted,line width=0.55pt] (7.10,0.95) -- (7.10,5.48);
  \draw[midgray!50,densely dotted,line width=0.50pt] (1.85,0.95) -- (1.85,3.55);
  \draw[midgray!50,densely dotted,line width=0.50pt] (8.85,0.95) -- (8.85,3.55);

  \draw[chargeink,densely dashed,line width=1.15pt]
    (1.15,0.95) -- (1.85,0.95) -- (1.85,2.988) -- (8.85,2.988) -- (8.85,0.95) -- (9.55,0.95);
  \fill[chargeink] (1.85,2.988) circle (1.7pt);
  \fill[chargeink] (8.85,2.988) circle (1.7pt);
  \draw[chargeink,fill=white,line width=0.75pt] (1.85,0.95) circle (1.7pt);
  \draw[chargeink,fill=white,line width=0.75pt] (8.85,0.95) circle (1.7pt);

  \draw[spinink,line width=1.35pt]
    (1.15,0.95) -- (3.60,0.95) -- (3.60,5.027) -- (7.10,5.027) -- (7.10,0.95) -- (9.55,0.95);
  \fill[spinink] (3.60,5.027) circle (2.0pt);
  \fill[spinink] (7.10,5.027) circle (2.0pt);
  \draw[spinink,fill=white,line width=0.75pt] (3.60,0.95) circle (1.7pt);
  \draw[spinink,fill=white,line width=0.75pt] (7.10,0.95) circle (1.7pt);

  \node[anchor=center,font=\scriptsize\bfseries,text=spinink] at (5.35,4.46)
    {\(\Unif[-R, R]\)};
  \node[anchor=center,font=\scriptsize,text=spinink] at (5.35,4.02)
    {\(\mu_{2k} = R^{2k}/(2k{+}1)\)};
  \node[anchor=center,font=\scriptsize,text=spinink] at (5.35,3.58)
    {Binder ratio \(9/5\)};

  \node[anchor=center,font=\scriptsize\bfseries,text=chargeink] at (5.35,2.24)
    {Staggered charge \(C\)};
  \node[anchor=center,font=\scriptsize,text=chargeink] at (5.35,1.80)
    {\(\Unif[-2R, 2R]\)};

  \node[anchor=north west,font=\scriptsize,text=subgray,align=left] at (1.30,5.64)
    {\(9/100 \le R \le 1/2\)\\[-1pt]\(R^2 \ge 81/10000\)};

  \draw[spinink,line width=1.35pt] (7.28,5.88) -- (7.74,5.88);
  \fill[spinink] (7.51,5.88) circle (1.7pt);
  \node[anchor=west,font=\scriptsize] at (7.82,5.88) {\(M(a),\,\Pi(a)\)};

  \draw[chargeink,densely dashed,line width=1.15pt] (7.28,5.50) -- (7.74,5.50);
  \fill[chargeink] (7.51,5.50) circle (1.5pt);
  \node[anchor=west,font=\scriptsize] at (7.82,5.50) {Charge \(C\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.28,6.14) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (9.55,6.25);

\foreach \u/\ul in {-2/-2, -1/-1, 0/0, 1/1, 2/2} {
  \pgfmathsetmacro{\xx}{5.35+1.75*\u}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.25) -- (\xx,6.12);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\ul\)};
}
\foreach \u in {-1.5,-0.5,0.5,1.5} {
  \pgfmathsetmacro{\xx}{5.35+1.75*\u}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.25) -- (\xx,6.18);
}
\node[font=\footnotesize] at (5.35,0.28) {Rescaled observable \(x / R\)};

\foreach \y/\yl in {0/0.0, 0.25/0.25, 0.5/0.50} {
  \pgfmathsetmacro{\yy}{0.95+8.1538*\y}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \draw[black,line width=0.6pt] (9.55,\yy) -- (9.42,\yy);
  \node[left=2pt,font=\scriptsize] at (1.15,\yy) {\(\yl\)};
}
\foreach \y in {0.125,0.375,0.625} {
  \pgfmathsetmacro{\yy}{0.95+8.1538*\y}
  \draw[black,line width=0.45pt] (1.15,\yy) -- (1.22,\yy);
  \draw[black,line width=0.45pt] (9.55,\yy) -- (9.48,\yy);
}
\node[rotate=90,font=\footnotesize] at (0.28,3.60) {Rescaled probability density \(R\,f(x)\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (9.95,6.22) {(b)};

\begin{scope}[shift={(12.10,4.72)}]
  \fill[spinfill!80] (0,0) circle (0.98);
  \begin{scope}
    \clip (0,0) circle (0.98);
    \fill[accentfill] (-1.05,0.20) rectangle (1.05,0.46);
  \end{scope}
  \draw[spinink,line width=0.95pt] (0,0) circle (0.98);
  \draw[spinink!65,densely dashed,line width=0.65pt] (-0.98,0) arc (180:0:0.98 and 0.25);
  \draw[spinink!85,line width=0.65pt] (-0.98,0) arc (180:360:0.98 and 0.25);
  \draw[accentink,line width=0.75pt] (-0.96,0.20) -- (0.96,0.20);
  \draw[accentink,line width=0.75pt] (-0.86,0.46) -- (0.86,0.46);
  \draw[black,->,line width=0.65pt] (0,-1.14) -- (0,1.24);
  \node[anchor=south,font=\scriptsize] at (0,1.22) {\(a \in S^2\)};
  \draw[accentink,->,line width=0.85pt] (0,0) -- (0.68,0.70);
  \fill[accentink] (0.68,0.70) circle (1.6pt);
  \node[anchor=south west,font=\scriptsize,text=accentink] at (0.68,0.72) {\(R\,d\)};
  \draw[black,line width=0.7pt] (1.58,-0.98) -- (1.58,0.98);
  \draw[accentink,line width=2.2pt] (1.58,0.20) -- (1.58,0.46);
  \draw[midgray,densely dotted,line width=0.55pt] (0.96,0.20) -- (1.58,0.20);
  \draw[midgray,densely dotted,line width=0.55pt] (0.86,0.46) -- (1.58,0.46);
  \node[anchor=west,font=\scriptsize] at (1.66,0.96) {\(+R\)};
  \node[anchor=west,font=\scriptsize] at (1.66,-0.96) {\(-R\)};
  \node[anchor=west,font=\scriptsize,text=accentink] at (1.66,0.33) {\(\mathrm dx/(2R)\)};
  \node[anchor=east,font=\scriptsize,text=spinink] at (-1.06,0.02) {\(S^2_R\)};
\end{scope}

\draw[midgray!35,line width=0.45pt] (10.10,3.26) -- (15.15,3.26);

\begin{scope}[shift={(10.15,1.02)}]
  \foreach \ix in {0,1,2} {
    \draw[midgray!70,line width=0.6pt] (0.20+0.64*\ix,0.38) -- (0.20+0.64*\ix,1.66);
    \draw[midgray!70,line width=0.6pt] (0.20,0.38+0.64*\ix) -- (1.48,0.38+0.64*\ix);
  }
  \foreach \ix in {0,1,2} {
    \foreach \iy in {0,1,2} {
      \pgfmathtruncatemacro{\parity}{mod(\ix+\iy,2)}
      \ifnum\parity=0
        \fill[spinink] (0.20+0.64*\ix,0.38+0.64*\iy) circle (2.3pt);
      \else
        \draw[spinink,fill=white,line width=0.85pt] (0.20+0.64*\ix,0.38+0.64*\iy) circle (2.3pt);
      \fi
    }
  }
  \node[anchor=north,font=\scriptsize,text=subgray] at (0.84,0.22) {\(\varepsilon_i = (-1)^{i_1+i_2}\)};

  \node[anchor=west,font=\scriptsize\bfseries,text=spinink] at (1.82,1.64)
    {Repulsive (\(+U\))};
  \node[anchor=west,font=\scriptsize,text=subgray] at (1.82,1.30)
    {\((M^x,M^y,M^z),\; q\)};

  \draw[accentink,<->,line width=0.85pt] (2.78,1.08) -- (2.78,0.68);
  \node[anchor=west,font=\scriptsize,text=accentink] at (2.90,0.88) {Shiba \(J\)};

  \node[anchor=west,font=\scriptsize\bfseries,text=chargeink] at (1.82,0.44)
    {Attractive (\(-U\))};
  \node[anchor=west,font=\scriptsize,text=subgray] at (1.82,0.10)
    {\((\re D,-\im D,C/2),\; p = \frac{2}{3}q\)};
\end{scope}
\end{tikzpicture}
\caption{Limiting order-parameter distributions and Shiba duality in the half-filled square-lattice Fermi--Hubbard model~\eqref{eq:intro-H}.
\textbf{(a)} Rescaled limiting probability densities \(R\,f(x)\) versus \(x/R\) along every joint strong-coupling limit \(\ell \to \infty\), \(t/U \to 0\) (Theorem~\ref{thm:main-joint}). For every fixed unit axis \(a \in S^2\), both the repulsive staggered magnetization \(M(a)\) and the attractive pseudospin \(\Pi(a)\) converge weakly to \(\Unif[-R, R]\) (solid blue curve, shaded pale blue, density \(1/2\) on \([-1,1]\)) with even moments \(R^{2k}/(2k+1)\) and universal Binder ratio \(9/5\); the full staggered charge \(C = 2\Pi(e_3)\) converges weakly to \(\Unif[-2R, 2R]\) (dashed plum curve, shaded pale plum, density \(1/4\) on \([-2,2]\)), with certified radius bounds \(9/100 \le R \le 1/2\) (\(R^2 \ge 81/10000\)).
\textbf{(b)} Top: geometric origin of the flat projection law via Archimedes' hat-box projection of normalized surface area on the sphere \(S^2_R\) onto an arbitrary unit axis \(a \in S^2\). Bottom: checkerboard sublattice sign \(\varepsilon_i = (-1)^{i_1+i_2}\) on the even torus and the exact partial particle--hole (Shiba) unitary equivalence \(J\) mapping repulsive staggered spin \((M^x, M^y, M^z)\) to attractive pseudospin \((\re D, -\im D, C/2)\) (where \(\re D = (D^\dagger+D)/2\) and \(-\im D = (D^\dagger-D)/(2\ii)\)) and enforcing \(p = \frac{2}{3} q\) at every finite even volume (Theorem~\ref{thm:main-finite}).}
\label{fig:distributions}
\end{figure}

\subsection{Main results}\label{subsec:main-results}

Let \(\Lambda_\ell = (\Z/\ell\Z)^2\) be the periodic square torus of positive even side length \(\ell \in \{2, 4, 6, \dots\}\) and volume \(V = \ell^2\), equipped with checkerboard sign \(\varepsilon_i = (-1)^{i_1 + i_2}\) and an arbitrary injective enumeration \(o : \Lambda_\ell \times \{\uparrow,\downarrow\} \hookrightarrow \Nat\) of the fermionic modes defining the Jordan--Wigner signs (Section~\ref{sec:model}). A normalized vector \(\psi\) in the full electronic Fock space is a \emph{canonical half-filled ground state} of \(H_\ell(t, u)\) if \((N_\uparrow + N_\downarrow)\psi = V\psi\) and \(\psi\) minimizes \(\re\langle \phi, H_\ell(t,u)\phi\rangle\) over all normalized vectors in the half-filled sector \(N_\uparrow + N_\downarrow = V\), with no constraint on the individual spin populations \(N_\uparrow, N_\downarrow\), total spin, or reality.

Using physical spin-\(1/2\) operators \(S_i^\alpha = \sigma_i^\alpha/2\) (\(\alpha \in \{x,y,z\}\)), define the staggered magnetization along any real vector \(a = (a_1, a_2, a_3) \in \R^3\) and its total squared intensity by
\begin{equation}\label{eq:intro-M}
\begin{aligned}
  M^\alpha := \frac{1}{V} \sum_{i \in \Lambda_\ell} \varepsilon_i S_i^\alpha,
  \qquad
  M(a) &:= a_1 M^x + a_2 M^y + a_3 M^z,\\
  q_\ell &:= \re\bigl\langle v, \bigl((M^x)^2 + (M^y)^2 + (M^z)^2\bigr) v\bigr\rangle.
\end{aligned}
\end{equation}
On the attractive side, let \(\Delta_i := c_{i\downarrow} c_{i\uparrow}\) be the on-site pair annihilation operator, \(D := V^{-1}\sum_i \Delta_i\) its spatial mean, and \(C := V^{-1}\sum_i \varepsilon_i (n_{i\uparrow} + n_{i\downarrow} - 1)\) the staggered charge density relative to unity. Define the untruncated complex pair density (explicitly retaining the diagonal \(i = j\) terms) and the attractive pseudospin along \(a \in \R^3\) by
\begin{equation}\label{eq:intro-Pi}
  p_\ell := \frac{1}{V^2} \sum_{x,y \in \Lambda_\ell} \langle w, \Delta_x^\dagger \Delta_y w\rangle,
  \qquad
  \Pi(a) := a_1\,\frac{D^\dagger + D}{2} + a_2\,\frac{D^\dagger - D}{2\ii} + a_3\,\frac{C}{2}.
\end{equation}
For a Hermitian operator \(A\) on the electronic Fock space and a normalized state \(\psi\), a probability measure \(\mu\) on \(\R\) is the \emph{spectral law} of \(A\) in \(\psi\) if \(A = U^\dagger \operatorname{diag}(r) U\) for a unitary \(U\) and real eigenvalues \(r(\sigma)\) with \(\mu = \sum_\sigma \abs{(U\psi)_\sigma}^2 \delta_{r(\sigma)}\). In particular, only one observable is measured at a time; no joint probability distribution for noncommuting components is assumed.

Our results are organized into four main theorems covering finite-volume duality, the infinite-volume Heisenberg limit, the arbitrary joint strong-coupling limit of all macroscopic distributions and ordered products, and fixed-site local correlations together with iterated limit orders.

\begin{theorem}[Finite-volume canonical symmetries and Shiba duality]\label{thm:main-finite}
For every positive even side length \(\ell \in \{2, 4, 6, \dots\}\), every injective fermionic mode ordering \(o\), and all \(t, u \in \R\), the Hamiltonian \(H_\ell(t, u)\) admits at least one canonical half-filled ground state. Moreover, whenever \(t > 0\) and \(U > 0\), let \(v\) and \(w\) be independently chosen canonical half-filled ground states of \(H_\ell(t, U)\) and \(H_\ell(t, -U)\), respectively. Then:
\begin{enumerate}
  \item \emph{Singlet uniqueness.} Both \(v\) and \(w\) are total-spin singlets (\(T^+ v = T^- v = 0\), \(T^+ w = T^- w = 0\)) and are each unique up to a global complex phase in the full canonical half-filled sector (Theorem~\ref{thm:lieb-singlet}).
  \item \emph{Exact pair--spin identities.} The complex pair density is real and satisfies \(p_\ell = \frac{2}{3} q_\ell\); for every finite list of vectors \(a_1, \dots, a_m \in \R^3\), the ordered matrix-product expectations coincide:
  \begin{equation}\label{eq:intro-words}
    \langle w, \Pi(a_1)\cdots \Pi(a_m) w\rangle = \langle v, M(a_1)\cdots M(a_m) v\rangle
  \end{equation}
  (Theorem~\ref{thm:finite-identities}). On the minimal \(2 \times 2\) torus (\(\ell = 2\)), where summing each positive-direction link and its reverse counts each of the four undirected edges twice, the identity \(p_2 = \frac{2}{3} q_2\) holds equally for the single-counted four-bond Hamiltonian (Proposition~\ref{prop:small-torus}).
  \item \emph{Common spectral laws.} For every unit vector \(a \in S^2\), there exists a unique probability measure \(\mu_{\ell,a}\) on \(\R\) that is simultaneously the spectral law of \(M(a)\) in \(v\) and of \(\Pi(a)\) in \(w\) (and is independent of \(a \in S^2\)); similarly, \(C\) admits a unique spectral law \(\nu_\ell\) in \(w\), obtained from \(\mu_{\ell,e_3}\) by rescaling by \(2\) (Theorem~\ref{thm:finite-identities}).
\end{enumerate}
\end{theorem}

On the infinite square lattice \(\Z^2\), let \(\TI\) denote the space of translation-invariant states on finite spin-\(1/2\) ladder words whose restriction to every finite subset lies in the closed convex hull of pure vector states (Section~\ref{subsec:spin-model}). Define the order radius \(R := M/2 \ge 0\) as half the supremum of the Pauli \(x\)-magnetization \(\re\omega(S_0^+ + S_0^-)\) over all translation-invariant minimizers of the sublattice-gauged isotropic XXZ energy density at parameters \((t, K, \mu) = (1/2, 1, 2)\). Let \(\sigma_{S^2}\) denote normalized rotation-invariant surface measure on the unit sphere \(S^2 \subset \R^3\).

\begin{theorem}[Unique isotropic Heisenberg minimizer and certified radius]\label{thm:main-heisenberg}
On the infinite square lattice \(\Z^2\):
\begin{enumerate}
  \item \emph{Certified order radius.} The physical staggered-magnetization radius obeys
  \begin{equation}\label{eq:intro-R}
    0 < \frac{9}{100} \le R \le \frac{1}{2},
    \qquad
    R^2 \ge \frac{81}{10000},
    \qquad
    \frac{2}{3} R^2 \ge \frac{54}{10000}
  \end{equation}
  (Proposition~\ref{prop:radius-bounds}).
  \item \emph{Uniqueness of the isotropic minimizer.} Among all translation-invariant minimizers \(\omega \in \TI\) of the physical nearest-neighbor Heisenberg energy density \(e_{\mathrm{H}}(\omega) = \sum_{a \in \{1,2\}} \re\omega(\mathbf{S}_0 \cdot \mathbf{S}_{e_a})\) (without restricting to periodic-torus limits), there exists a unique \(SU(2)\)-isotropic state \(\omega_*\) (Theorem~\ref{thm:unique-heis}).
  \item \emph{Common Bragg mass and window moments.} The single-component physical spin structure factor \(\re\omega_*(S_0^x S_i^x)\) admits a finite spectral measure \(\mu_*\) on the Brillouin torus \(\T^2\) with total mass \(\mu_*(\T^2) = 1/4\) and Bragg atom \(\mu_*(\{(\pi,\pi)\}) = R^2/3 \ge 27/10000\). In particular, the set of \((\pi,\pi)\) Bragg masses across all isotropic minimizers is the singleton \(\{R^2/3\}\), and along growing \(n \times n\) squares the staggered \(z\)-spin window moments of \(\omega_*\) converge for every \(k \in \Nat\) to the uniform moment
  \begin{equation}\label{eq:intro-unif-moment}
    u_k(R) := \frac{1}{2R} \int_{-R}^R x^k\,\mathrm dx
    = \begin{cases}
      \dfrac{R^k}{k+1}, & k \text{ even},\\[6pt]
      0, & k \text{ odd}
    \end{cases}
  \end{equation}
  (Theorem~\ref{thm:unique-heis}).
\end{enumerate}
\end{theorem}

A \emph{joint strong-coupling sequence} is any sequence of finite even tori \(\Lambda_{\ell_n}\) (\(\ell_n \ge 2\) even), arbitrary mode orderings \(o_n\), positive couplings \(t_n, U_n > 0\), and independently chosen canonical half-filled ground states \(v_n\) of \(H_{\ell_n}(t_n, U_n)\) and \(w_n\) of \(H_{\ell_n}(t_n, -U_n)\) satisfying \(\ell_n \to \infty\) and \(t_n/U_n \to 0\) as \(n \to \infty\), with \emph{no restriction whatsoever on the relative rate} of \(\ell_n\) and \(t_n/U_n\).

\begin{theorem}[Joint strong-coupling limit for distributions and spherical integrals]\label{thm:main-joint}
Along every joint strong-coupling sequence (\(\ell_n \to \infty\) even, \(t_n/U_n \to 0^+\)):
\begin{enumerate}
  \item \emph{Scalar order parameters.} The repulsive squared staggered magnetization and attractive untruncated pair density satisfy
  \begin{equation}\label{eq:intro-scalars}
    \lim_{n\to\infty} q_{\ell_n} = R^2 \ge \frac{81}{10000},
    \qquad
    \lim_{n\to\infty} p_{\ell_n} = \frac{2}{3} R^2 \ge \frac{54}{10000}.
  \end{equation}
  \item \emph{All moments and universal Binder ratio.} For every unit axis \(a \in S^2\) and every integer \(k \ge 0\),
  \begin{equation}\label{eq:intro-moments}
  \begin{aligned}
    \lim_{n\to\infty} \re\langle v_n, M(a)^k v_n\rangle
    &= \lim_{n\to\infty} \re\langle w_n, \Pi(a)^k w_n\rangle = u_k(R),\\
    \lim_{n\to\infty} \re\langle w_n, C^k w_n\rangle &= u_k(2R).
  \end{aligned}
  \end{equation}
  In particular, the fourth-to-squared-second moment ratio (Binder ratio) satisfies
  \begin{equation}\label{eq:intro-binder}
    \lim_{n\to\infty} \frac{\re\langle v_n, (M^z)^4 v_n\rangle}{\bigl(\re\langle v_n, (M^z)^2 v_n\rangle\bigr)^2} = \frac{9}{5}
  \end{equation}
  (and identically for \(M(a)\), \(\Pi(a)\), and \(C\) along every unit axis \(a \in S^2\)).
  \item \emph{Weak convergence of spectral laws.} For every unit axis \(a \in S^2\) and every sequence of probability measures \(\mu_n\) such that, for each \(n\), \(\mu_n\) is the spectral law of either \(M(a)\) in \(v_n\) or \(\Pi(a)\) in \(w_n\), \(\mu_n\) converges weakly to \(\Unif[-R, R]\):
  \begin{equation}\label{eq:intro-weak}
    \lim_{n\to\infty} \int_\R f(x)\,\mathrm d\mu_n(x) = \frac{1}{2R}\int_{-R}^R f(x)\,\mathrm dx
    \qquad \forall f \in C_b(\R).
  \end{equation}
  Likewise, the spectral law \(\nu_n\) of the staggered charge \(C\) in \(w_n\) converges weakly to \(\Unif[-2R, 2R]\).
  \item \emph{Ordered noncommuting products.} For every finite ordered list of real vectors \(a_1, \dots, a_m \in \R^3\) (not necessarily unit vectors), both ordered matrix-product expectations converge to the same normalized spherical surface integral:
  \begin{equation}\label{eq:intro-surface}
  \begin{aligned}
    \lim_{n\to\infty} \langle v_n, M(a_1)\cdots M(a_m) v_n\rangle
    &= \lim_{n\to\infty} \langle w_n, \Pi(a_1)\cdots \Pi(a_m) w_n\rangle\\
    &= \int_{S^2} \prod_{j=1}^m \bigl(R\,\langle a_j, d\rangle\bigr)\,\mathrm d\sigma_{S^2}(d)
  \end{aligned}
  \end{equation}
  (Theorems~\ref{thm:joint-lower}, \ref{thm:weak-laws}, and~\ref{thm:ordered-surface}).
\end{enumerate}
\end{theorem}

Beyond macroscopic spatial averages, the uniqueness of \(\omega_*\) in Theorem~\ref{thm:main-heisenberg} also identifies every fixed-site local correlation function without passing to subsequences, while joint convergence implies agreement of both iterated limit orders.

\begin{theorem}[Fixed-site local correlation words and iterated limits]\label{thm:main-local}
Restrict to even side lengths \(\ell \ge 4\) (where nearest-neighbor bonds are unrepeated) and let \(\pi_\ell : \Z^2 \to \Lambda_\ell\) be the natural torus projection:
\begin{enumerate}
  \item \emph{Local spin and pair words.} Let \(w = [(x_1, c_1), \dots, (x_k, c_k)] \in (\Z^2 \times \{+, -\})^*\) be any finite word of lattice sites and ladder signs (repetitions of sites are allowed). Writing \(S_i^+ := c_{i\uparrow}^\dagger c_{i\downarrow}\), \(S_i^- := c_{i\downarrow}^\dagger c_{i\uparrow}\), \(\Delta_i^+ := \Delta_i^\dagger = c_{i\uparrow}^\dagger c_{i\downarrow}^\dagger\), and \(\Delta_i^- := \Delta_i = c_{i\downarrow} c_{i\uparrow}\), every joint strong-coupling sequence (\(\ell_n \to \infty\), \(t_n/U_n \to 0^+\)) satisfies
  \begin{equation}\label{eq:intro-local-words}
    \lim_{n\to\infty} \Bigl\langle v_n, \prod_{r=1}^k S_{\pi_{\ell_n}(x_r)}^{c_r} v_n\Bigr\rangle
    = \lim_{n\to\infty} \Bigl\langle w_n, \prod_{r=1}^k \bigl(\varepsilon_{\pi_{\ell_n}(x_r)} \Delta_{\pi_{\ell_n}(x_r)}^{c_r}\bigr) w_n\Bigr\rangle
    = \omega_*(w),
  \end{equation}
  where \(\omega_*\) is the unique translation-invariant isotropic Heisenberg minimizer of Theorem~\ref{thm:main-heisenberg} (Theorem~\ref{thm:local-words}).
  \item \emph{Both iterated limit orders.} Along any two-parameter family indexed by \(\ell \to \infty\) and \(\rho = t/U \to 0^+\) (with arbitrary ground-state and mode-ordering choices), both iterated lower and upper limits agree:
  \begin{equation}\label{eq:intro-iterated}
    \lim_{\ell\to\infty} \liminf_{\rho\downarrow 0} q_{\ell,\rho}
    = \lim_{\ell\to\infty} \limsup_{\rho\downarrow 0} q_{\ell,\rho}
    = \lim_{\rho\downarrow 0} \liminf_{\ell\to\infty} q_{\ell,\rho}
    = \lim_{\rho\downarrow 0} \limsup_{\ell\to\infty} q_{\ell,\rho}
    = R^2,
  \end{equation}
  with the identical equalities holding for \(p_{\ell,\rho}\) with limit \(2R^2/3\) (Theorem~\ref{thm:iterated}).
  \item \emph{Strong-coupling-first ordinary inner limit.} For every fixed even side length \(\ell \ge 4\) and every sequence \(\rho_m = t_m/U_m \downarrow 0\) (with mode orderings allowed to vary with \(m\)), the ordinary inner limits \(\lim_{m\to\infty} q_{\ell,\rho_m}\), \(\lim_{m\to\infty} p_{\ell,\rho_m}\), and, for every unit axis \(a \in S^2\) and \(k \in \Nat\), \(\lim_{m\to\infty} \re\langle v_{\ell,\rho_m}, M(a)^k v_{\ell,\rho_m}\rangle\) exist and converge as \(\ell \to \infty\) to \(R^2\), \(2R^2/3\), and \(u_k(R)\), respectively (Theorem~\ref{thm:coupling-first}).
\end{enumerate}
\end{theorem}

\subsection{Relation to earlier work}\label{subsec:background}

The exact symmetry structure of the half-filled bipartite Hubbard model~\cite{Hubbard1963} rests on Shiba's partial particle--hole transformation~\cite{Shiba1972}, Lieb's spin-reflection-positivity proof of ground-state uniqueness and total-spin selection~\cite{Lieb1989}, and the \(SO(4)\) pseudospin algebra developed by Yang~\cite{Yang1989} and Yang and Zhang~\cite{YangZhang1990} (see also Kubo and Kishi~\cite{KuboKishi1990} for rigorous susceptibility bounds and Tasaki~\cite{Tasaki2020} for a comprehensive modern account). In our proof, we establish Lieb's singlet and uniqueness theorems directly from the electronic variational principle on finite forward-connected bipartite lattices with even volume and a sign-reversing involution (including every positive even square torus), without assuming any external theorem.

On the Heisenberg side, reflection positivity and infrared bounds~\cite{Frohlich1976,Dyson1978,Frohlich1978} established ground-state N\'eel order in three dimensions for spin \(1/2\)~\cite{Kennedy1988AF}, in two dimensions for \(S \ge 3/2\)~\cite{Neves1986} and \(S = 1\)~\cite[note~6]{Kubo1988}, and for the two-dimensional spin-\(1/2\) XY model~\cite{Kennedy1988XY}, while the two-dimensional isotropic spin-\(1/2\) Heisenberg antiferromagnet was recently resolved by a certified bootstrap proof~\cite{Chadha2026}. Our proof incorporates a fully verified Lean lower bound \(R^2 \ge 81/10000\) (\(M \ge 9/50\) in Pauli units) and the isotropic sum rule from the companion square-lattice XXZ development~\cite{SquareXXZLean}, and upgrades this to uniqueness of the isotropic translation-invariant energy-density minimizer \(\omega_*\) and convergence of all finite-window moments.

Controlled strong-coupling expansions establish the leading Heisenberg interaction with volume-independent control of effective interactions~\cite{Takahashi1977,MacDonald1988,DattaFernandezFrohlich1999,Bravyi2011}, yet such operator control alone does not determine the full-volume staggered correlations in an arbitrary joint thermodynamic and strong-coupling limit. Mishra and Senthilkumar~\cite{Mishra2026} (Theorem~1.2, Corollaries~1.3 and~1.8, Lemma~3.3, and Part~III) developed a breakthrough comparison method showing that in any joint limit \(\ell \to \infty\), \(t/U \to 0\), the staggered magnetization squared \(q_\ell\) is squeezed between \(3\gamma_-\) and \(3\gamma_+\) (the extremal Heisenberg single-component Bragg weights), and moreover gave a fixed-coupling lower bound \(\liminf_{\ell\to\infty} q_{\ell, t/U} \ge 0.00227\) for sufficiently small fixed \(t/U > 0\) using \(\gamma_- \ge 0.00076\). The present work proves every two-dimensional comparison step of the joint limit in a self-contained form inside Lean~4 and goes strictly beyond second-moment squeezing in four ways: (i)~it proves \(\gamma_- = \gamma_+ = R^2/3 \ge 27/10000\) (yielding \(q_\ell \to R^2 \ge 81/10000\) and \(p_\ell \to 2R^2/3 \ge 54/10000\)) and uniqueness of the isotropic minimizer \(\omega_*\); (ii)~it derives the full limiting probability distributions \(\Unif[-R, R]\) and \(\Unif[-2R, 2R]\), all moments, and the universal Binder ratio \(9/5\); (iii)~it proves convergence of arbitrary ordered noncommuting matrix products to normalized spherical surface integrals; and (iv)~it proves convergence of all fixed-site local spin and checkerboard-signed pair correlation words to \(\omega_*\).

In the theory of spontaneous symmetry breaking and finite-size scaling~\cite{Anderson1952,Binder1981,TangHirsch1989,Koma1994,Gerber2009,Tasaki2019}, the \(\Unif[-R, R]\) law and fourth-to-squared-second moment ratio \(9/5\) provide the exact zero-temperature equal-time electronic realization of an \(O(3)\)-symmetric order parameter rotating freely on the sphere \(S^2_R\) along sequences of finite-volume singlet ground states, upgrading the effective-theory and spacetime-averaged Monte Carlo analysis of~\cite{Gerber2009} to rigorous equal-time Born distributions. Experimentally, quantum gas microscopy has already resolved antiferromagnetic correlations and staggered-magnetization histograms in the repulsive Hubbard model~\cite{Mazurenko2017}, with quantitative comparisons to determinantal quantum Monte Carlo calculations~\cite{HumeniukBuechler2017}. On the attractive side, experiments have observed checkerboard doublon-density correlations~\cite{Mitra2018} and nonlocal fermion pairing using spin- and density-resolved imaging~\cite{Hartke2023}.

\subsection{Scope and organization}\label{subsec:org}

To keep every mathematical boundary explicit, we highlight four deliberate limitations of the results proved here:
\begin{enumerate}
  \item \emph{No thermodynamic limit at fixed positive \(t/U > 0\).} While Theorem~\ref{thm:main-local}(2) proves that \(\lim_{\rho\downarrow 0}\liminf_{\ell\to\infty} q_{\ell,\rho} = \lim_{\rho\downarrow 0}\limsup_{\ell\to\infty} q_{\ell,\rho} = R^2\) (and uniform joint convergence in Theorem~\ref{thm:iterated} immediately implies an existential threshold \(\rho_0 > 0\) with \(\liminf_{\ell\to\infty} q_{\ell,\rho} > 0\) for all \(0 < \rho \le \rho_0\)), we do \emph{not} prove the existence of the ordinary thermodynamic limit \(\lim_{\ell\to\infty} q_{\ell,\rho}\), an explicit fixed-coupling threshold \(\rho_0\), or distributional convergence at any fixed positive ratio \(\rho = t/U > 0\).
  \item \emph{Geometry and hopping convention.} All results treat uniform nearest-neighbor hopping on two-dimensional even square tori \(\Lambda_\ell\) at zero temperature and exact canonical half filling. On the minimal torus \(\ell = 2\), summing each positive-direction link and its reverse counts each undirected edge twice; Proposition~\ref{prop:small-torus} also records \(p_2 = \frac{2}{3} q_2\) for the single-counted four-bond Hamiltonian. Fixed-site local correlation words (Theorem~\ref{thm:main-local}(1)) and the strong-coupling-first inner limit (Theorem~\ref{thm:main-local}(3)) are stated for even \(\ell \ge 4\).
  \item \emph{Isotropic uniqueness.} Uniqueness in Theorem~\ref{thm:main-heisenberg} holds among translation-invariant \emph{isotropic} energy-density minimizers of the Heisenberg model, not among arbitrary anisotropic extremal minimizers.
  \item \emph{Value of the order radius \(R\).} The radius \(R = M/2\) is defined variationally and rigorously bounded by \(9/100 \le R \le 1/2\) (\(R^2 \ge 81/10000\)); determining its exact analytical value (numerically \(R \approx 0.307\), \(R^2 \approx 0.094\)~\cite{Sandvik1997}) remains open.
\end{enumerate}

The remainder of the paper is organized as follows. Section~\ref{sec:model} defines the electronic Hamiltonian, macroscopic observables, spectral laws, and infinite-volume spin states. Section~\ref{sec:finite} proves the finite-volume canonical reduction, Lieb singlet uniqueness, Shiba duality, and exact spectral identities (Theorem~\ref{thm:main-finite}). Section~\ref{sec:heisenberg} proves uniqueness of the isotropic Heisenberg minimizer (Theorem~\ref{thm:main-heisenberg}), establishes the second-order electronic variational comparison and charge-defect bounds, and develops mesoscopic window convergence together with the linear regime \(\ell t/U \to 0\). Section~\ref{sec:multiscale} removes all rate restrictions via the product-measurement readout, all-coupling current bounds, local separating-field inequalities, inductive tail decay, and uniform scale selection, completing the proof of \(q_\ell \to R^2\) in arbitrary joint limits. Section~\ref{sec:distributions} transfers scalar convergence to all moments, weak convergence of spectral laws, ordered noncommuting spherical surface integrals, fixed-site local spin and pair words, and iterated limits (Theorems~\ref{thm:main-joint} and~\ref{thm:main-local}). Section~\ref{sec:discussion} discusses physical implications and open problems, and Appendix~\ref{app:verification} documents the companion Lean~4.36.0 formalization (publicly available at \url{https://github.com/takkyu2/hubbard-neel-distribution-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25667893}), including the declaration concordance, section-by-section module mapping, and archived verification record.

\section{Microscopic Model and Order Parameters}\label{sec:model}

This section fixes the exact mathematical definitions of the finite-torus Fermi--Hubbard Hamiltonian, the macroscopic spin, pair, and charge observables, the single-observable spectral measures, and the infinite-volume spin state space. Complete cross-references to the corresponding Lean definitions are tabulated in Appendix~\ref{app:verification}.

\subsection{Electronic Hamiltonian on even square tori}\label{subsec:electronic-H}

Let \(\Z^2\) be the infinite square lattice with positive unit steps \(e_1 = (1,0)\) and \(e_2 = (0,1)\). For any integer \(m \ge 1\) such that \(\ell := m + 1\) is even (so \(\ell \in \{2, 4, 6, \dots\}\)), let \(\Lambda_\ell := (\Z/\ell\Z)^2\) be the periodic square torus of volume \(V := \abs{\Lambda_\ell} = \ell^2\), equipped with the checkerboard sign
\begin{equation}\label{eq:checker}
  \varepsilon_i := (-1)^{i_1 + i_2},
  \qquad i = (i_1, i_2) \in \Lambda_\ell,
\end{equation}
which is well defined because \(\ell\) is even and satisfies \(\varepsilon_{i + e_a} = -\varepsilon_i\) for \(a \in \{1, 2\}\). More generally, for finite-volume structural arguments in Section~\ref{sec:finite}, we work on a finite bipartite lattice \(G\) on a vertex set \(X\) equipped with two directed neighbor maps \(i \mapsto i_a\) (\(a \in \{1, 2\}\)) and a sign function \(\varepsilon : X \to \{\pm 1\}\) satisfying \(\varepsilon_{i_a} = -\varepsilon_i\), calling \(G\) \emph{forward-connected} if every vertex is reachable from any other by iterating the two maps \(i \mapsto i_a\).

The set of fermionic modes is \(\mathcal M_\ell := \Lambda_\ell \times \{\uparrow, \downarrow\}\). Let \(\Omega_\ell := \{0,1\}^{\mathcal M_\ell}\) be the occupation-number basis, with electronic Fock space \(\mathcal H_\ell := \C^{\Omega_\ell}\), squared norm \(\norm{\psi}^2 := \sum_{\sigma \in \Omega_\ell} \abs{\psi(\sigma)}^2\), and expectation value \(\langle \psi, A\psi\rangle := \sum_\sigma \overline{\psi(\sigma)} (A\psi)(\sigma)\). Fix an arbitrary injective mode enumeration \(o : \mathcal M_\ell \hookrightarrow \Nat\). For each mode \(\alpha = (i, s) \in \mathcal M_\ell\), define the creation and annihilation operators \(c_{i,s}^\dagger, c_{i,s}\) on \(\mathcal H_\ell\) by the standard Jordan--Wigner representation~\cite{JordanWigner1928}
\begin{equation}\label{eq:jw}
  c_{i,s}^\dagger := D_o(i,s)\, b_{i,s}^+,
  \qquad
  c_{i,s} := D_o(i,s)\, b_{i,s}^-,
  \qquad
  D_o(i,s)\,\sigma := \Bigl(\prod_{\beta \in \mathcal M_\ell:\, o(\beta) < o(i,s)} (-1)^{\sigma(\beta)}\Bigr)\sigma,
\end{equation}
where \(b_{i,s}^+\) and \(b_{i,s}^-\) raise and lower the single occupancy bit at mode \((i,s)\) without signs. These operators satisfy the canonical anticommutation relations \(\{c_{i,s}, c_{j,s'}^\dagger\} = \delta_{ij}\delta_{ss'}\Id\) and \(\{c_{i,s}, c_{j,s'}\} = 0\) for every injective ordering \(o\).

Set \(E_{ij}^{s s'} := c_{i,s}^\dagger c_{j,s'}\), the local occupation \(n_{i,s} := E_{ii}^{ss}\), the spin-resolved total number operators \(N_s := \sum_{i \in \Lambda_\ell} n_{i,s}\), and the doublon count \(D_{\mathrm{occ}} := \sum_{i \in \Lambda_\ell} n_{i\uparrow} n_{i\downarrow}\). For real hopping \(t\) and on-site interaction \(u\), the Fermi--Hubbard Hamiltonian on \(\Lambda_\ell\) is
\begin{equation}\label{eq:H-def}
  H_\ell(t, u)
  := -t \sum_{i \in \Lambda_\ell} \sum_{a \in \{1,2\}} \sum_{s \in \{\uparrow,\downarrow\}}
      \bigl(E_{i,\, i+e_a}^{ss} + E_{i+e_a,\, i}^{ss}\bigr)
    + u \sum_{i \in \Lambda_\ell} n_{i\uparrow} n_{i\downarrow}.
\end{equation}
No chemical potential or constant energy shift is added. For every even \(\ell \ge 4\), \(i + e_a \ne i - e_a\) in \(\Lambda_\ell\), so each undirected nearest-neighbor bond appears once in~\eqref{eq:H-def} together with its Hermitian conjugate; at \(\ell = 2\), each unordered nearest-neighbor pair is connected by two periodic links in~\eqref{eq:H-def}, and Proposition~\ref{prop:small-torus} verifies the exact finite-volume condensate identity equally for the single-counted four-bond \(2 \times 2\) torus.

\begin{definition}[Canonical half-filled ground states]\label{def:ground}
A vector \(\psi \in \mathcal H_\ell\) is \emph{half-filled} if \((N_\uparrow + N_\downarrow)\psi = V\psi\). It is a \emph{canonical half-filled ground state} of \(H_\ell(t,u)\) if \(\norm{\psi}^2 = 1\), \((N_\uparrow + N_\downarrow)\psi = V\psi\), and
\begin{equation}\label{eq:rayleigh}
  \re\langle \psi, H_\ell(t,u)\psi\rangle \le \re\langle \phi, H_\ell(t,u)\phi\rangle
\end{equation}
for every half-filled unit vector \(\phi \in \mathcal H_\ell\).
\end{definition}

We emphasize that~\eqref{eq:rayleigh} minimizes over the entire canonical sector \(N_\uparrow + N_\downarrow = V\), without restricting to spin-balanced states (\(N_\uparrow = N_\downarrow = V/2\)), spin singlets, or real wavefunctions.

\subsection{Macroscopic order parameters and spectral laws}\label{subsec:observables}

At each site \(i \in \Lambda_\ell\), the physical electronic spin-\(1/2\) operators (normalized as \(\sigma/2\)) are
\begin{equation}\label{eq:local-spin}
  S_i^+ := E_{ii}^{\uparrow\downarrow},
  \quad
  S_i^- := E_{ii}^{\downarrow\uparrow},
  \quad
  S_i^x := \frac{S_i^+ + S_i^-}{2},
  \quad
  S_i^y := \frac{S_i^+ - S_i^-}{2\ii},
  \quad
  S_i^z := \frac{n_{i\uparrow} - n_{i\downarrow}}{2},
\end{equation}
and the total spin ladder operators are \(T^\pm := \sum_{i \in \Lambda_\ell} S_i^\pm\). A vector \(\psi \in \mathcal H_\ell\) is a \emph{spin singlet} if \(T^+ \psi = 0\) and \(T^- \psi = 0\).

For any site-indexed family of operators \(A_i\), denote its staggered spatial average by \(\mathcal S(A) := V^{-1}\sum_{i \in \Lambda_\ell} \varepsilon_i A_i\). The macroscopic repulsive order parameters are \(M^\alpha := \mathcal S(S^\alpha)\) (\(\alpha \in \{x,y,z\}\)), the directional staggered magnetization
\begin{equation}\label{eq:mag-a}
  M(a) := a_1 M^x + a_2 M^y + a_3 M^z
  \qquad (a = (a_1, a_2, a_3) \in \R^3),
\end{equation}
and the total squared staggered magnetization \(q_\ell := \re\langle v, ((M^x)^2 + (M^y)^2 + (M^z)^2) v\rangle\) in a repulsive ground state \(v\).

On the attractive side, define the local on-site pair annihilation operator (removing the spin-up electron first), the uniform pair field, and the staggered charge operator by
\begin{equation}\label{eq:pair-charge}
  \Delta_i := c_{i\downarrow} c_{i\uparrow},
  \qquad
  D := \frac{1}{V} \sum_{i \in \Lambda_\ell} \Delta_i,
  \qquad
  C := \frac{1}{V} \sum_{i \in \Lambda_\ell} \varepsilon_i (n_{i\uparrow} + n_{i\downarrow} - 1).
\end{equation}
In an attractive ground state \(w\), the untruncated complex pair density (retaining the diagonal \(x = y\) terms) and the directional pseudospin operator are
\begin{equation}\label{eq:pseudo-a}
  p_\ell := \frac{1}{V^2} \sum_{x, y \in \Lambda_\ell} \langle w, \Delta_x^\dagger \Delta_y w\rangle
  = \langle w, D^\dagger D w\rangle,
  \qquad
  \Pi(a) := a_1\,\frac{D^\dagger + D}{2} + a_2\,\frac{D^\dagger - D}{2\ii} + a_3\,\frac{C}{2}.
\end{equation}
Note that all powers \(\Pi(a)^k\) and ordered products \(\Pi(a_1)\cdots\Pi(a_m)\) are formed in the full electronic Fock space \(\mathcal H_\ell\) before taking expectation values in \(w\): since \(D\) and \(D^\dagger\) change the total electron number by \(\pm 2\), projecting \(\Pi(a)\) onto the canonical sector prior to squaring would discard the intermediate transitions and alter the moments.

\begin{definition}[Single-observable spectral law]\label{def:spectral}
Let \(\psi \in \mathcal H_\ell\) satisfy \(\norm{\psi}^2 = 1\) and let \(A\) be a linear operator on \(\mathcal H_\ell\). A Borel probability measure \(\mu\) on \(\R\) is a \emph{spectral law} of \(A\) in \(\psi\) if there exist a unitary operator \(U\) on \(\mathcal H_\ell\) (\(U^\dagger U = \Id\)) and a real-valued eigenvalue function \(r : \Omega_\ell \to \R\) such that \(A = U^\dagger \operatorname{diag}(r) U\) and
\begin{equation}\label{eq:born-law}
  \mu = \sum_{\sigma \in \Omega_\ell} \abs{(U\psi)(\sigma)}^2 \,\delta_{r(\sigma)}.
\end{equation}
\end{definition}

For any spectral law \(\mu\) of \(A\) in \(\psi\), its moments satisfy \(\int_\R x^k\,\mathrm d\mu(x) = \re\langle \psi, A^k \psi\rangle\) for all \(k \in \Nat\). By finite-support polynomial interpolation (Lemma~\ref{lem:spectral-unique}), the spectral law of a given operator in a given vector is unique whenever it exists.

\subsection{Infinite-volume spin states and the order radius}\label{subsec:spin-model}

To formulate the limiting spin model independently of finite tori, consider the infinite square lattice \(\Z^2\). On any finite site set \(X\), let \(\Omega_X^{\mathrm{spin}} := \{0,1\}^X\) be the spin-\(1/2\) basis with pure Hilbert space \(\mathcal H_X^{\mathrm{spin}} := \C^{\Omega_X^{\mathrm{spin}}}\), and let \(b_i^+, b_i^-\) denote the single-site spin raising and lowering operators on \(\mathcal H_X^{\mathrm{spin}}\) (without fermionic signs). A \emph{spin ladder word} on \(X\) is a finite list \(w = [(x_1, c_1), \dots, (x_k, c_k)] \in (X \times \{+,-\})^*\), representing the product operator \(W_X(w) := \prod_{r=1}^k b_{x_r}^{c_r}\). For a unit vector \(\phi \in \mathcal H_X^{\mathrm{spin}}\), write \(\mu_\phi(w) := \langle \phi, W_X(w)\phi\rangle\).

An infinite-volume \emph{spin state} is a function \(\omega : (\Z^2 \times \{+,-\})^* \to \C\), endowed with the product topology of pointwise convergence on words.

\begin{definition}[Translation-invariant spin states and the variational radius]\label{def:spin-states}
\leavevmode
\begin{enumerate}
  \item A spin state \(\omega\) is \emph{local}, written \(\omega \in \mathcal S_{\mathrm{loc}}\), if for every finite set \(X\) and injection \(f : X \hookrightarrow \Z^2\), the pulled-back functional \(w \mapsto \omega(f(w))\) lies in the closed convex hull of \(\{\mu_\phi : \phi \in \mathcal H_X^{\mathrm{spin}},\, \norm{\phi}^2 = 1\}\). It belongs to \(\TI \subset \mathcal S_{\mathrm{loc}}\) if in addition it is \(\Z^2\)-translation invariant: \(\omega(w + x) = \omega(w)\) for all \(x \in \Z^2\) and all words \(w\).
  \item Writing \(n_x := b_x^+ b_x^-\), define on \(\TI\) the physical Heisenberg energy density and the sublattice-gauged isotropic XXZ energy density (at parameters \(t = 1/2\), \(K = 1\), chemical potential \(\mu = 2\)) by
  \begin{align}
    e_{\mathrm{H}}(\omega)
    &:= \sum_{a \in \{1,2\}} \Bigl(\re\omega(b_0^+ b_{e_a}^-) + \re\omega(n_0 n_{e_a}) - \frac{\re\omega(n_0) + \re\omega(n_{e_a})}{2} + \frac{1}{4}\Bigr),
    \label{eq:spin-energy}\\
    e_{\mathrm{XXZ}}(\omega)
    &:= -\sum_{a \in \{1,2\}} \re\omega(b_0^+ b_{e_a}^-) - 2\,\re\omega(n_0) + \sum_{a \in \{1,2\}} \re\omega(n_0 n_{e_a}).
    \label{eq:xxz-energy}
  \end{align}
  A state \(\omega \in \TI\) is a \emph{Heisenberg energy-density minimizer} if \(e_{\mathrm{H}}(\omega) \le e_{\mathrm{H}}(\eta)\) for all \(\eta \in \TI\).
  \item Define the maximal Pauli magnetization \(M\) and physical spin-\(1/2\) radius \(R\) by
  \begin{equation}\label{eq:M-R-def}
    M := \sup\Bigl\{\re\omega(b_0^- + b_0^+) : \omega \in \TI,\; e_{\mathrm{XXZ}}(\omega) = \inf_{\eta \in \TI} e_{\mathrm{XXZ}}(\eta)\Bigr\},
    \qquad
    R := \frac{M}{2}.
  \end{equation}
  \item A spin state \(\omega\) is \emph{isotropic} if it is invariant under all global \(z\)-axis phase rotations \(\omega(w) \mapsto \bigl(\prod_{(i,c)\in w} z_c\bigr)\omega(w)\) (\(z_+ = \bar z\), \(z_- = z\), \(\abs{z} = 1\)) and under all \(xz\)-plane rotations defined recursively on the ladder algebra by \((T_{a,b}\omega)([]) := \omega([])\) and
  \begin{equation}\label{eq:turn-def}
  \begin{aligned}
    (T_{a,b}\omega)((i,c) \cdot w)
    &:= a^2 (T_{a,b}\omega_{(i,c)})(w) - b^2 (T_{a,b}\omega_{(i,\bar c)})(w)\\
    &\quad + ab\bigl((T_{a,b}\omega)(w) - 2(T_{a,b}\omega_{(i,+)(i,-)})(w)\bigr)
  \end{aligned}
  \end{equation}
  for all real \(a, b\) with \(a^2 + b^2 = 1\), where \(\omega_u(v) := \omega(u \cdot v)\) and \(\bar c\) flips the ladder sign.
  \item A finite Borel measure \(\mu\) on the Brillouin torus \(\T^2 = S^1 \times S^1\) (in multiplicative coordinates \(k = (k_1, k_2)\)) is a \emph{spectral measure} for the single-component physical spin two-point function of \(\omega\) if for every \(i = (i_1, i_2) \in \Z^2\),
  \begin{equation}\label{eq:bragg-spectrum}
    \int_{\T^2} k_1^{i_1} k_2^{i_2}\,\mathrm d\mu(k)
    = \frac{1}{4}\re\omega\bigl(b_0^+ b_i^+ + b_0^+ b_i^- + b_0^- b_i^+ + b_0^- b_i^-\bigr)
    = \re\omega(S_0^x S_i^x).
  \end{equation}
  Let
  \[
    \mathcal W_{\mathrm{Bragg}} := \bigl\{\mu(\{(-1,-1)\}) : \omega \text{ is an isotropic Heisenberg minimizer and } \mu \text{ satisfies~\eqref{eq:bragg-spectrum}}\bigr\},
  \]
  and define \(\gamma_- := \inf \mathcal W_{\mathrm{Bragg}}\) and \(\gamma_+ := \sup \mathcal W_{\mathrm{Bragg}}\).
\end{enumerate}
\end{definition}

On \(\TI\), translation invariance gives \(\re\omega(n_{e_a}) = \re\omega(n_0)\), so \(e_{\mathrm{H}}(\omega) = \sum_{a=1,2} \re\omega(S_0^x S_{e_a}^x + S_0^y S_{e_a}^y + S_0^z S_{e_a}^z)\) is precisely the physical nearest-neighbor Heisenberg exchange energy per site. Notice that the minimizers in Definition~\ref{def:spin-states}(2) are quantified over \emph{all} translation-invariant states \(\TI\), rather than restricted to limits of finite periodic ground states.

\section{Finite-Volume Symmetries and Shiba Duality}\label{sec:finite}

In this section we prove Theorem~\ref{thm:main-finite} on every finite forward-connected bipartite lattice \(G\) with even vertex count \(\abs{X}\) and a sign-reversing involution \(p : X \to X\) (in particular, on every positive even square torus \(\Lambda_\ell\), \(\ell \ge 2\)). Neither Lieb's theorem nor any spin-balance restriction is assumed as an external input: both singlet symmetry and phase uniqueness are derived directly from the canonical half-filled Rayleigh minimization problem~\eqref{eq:rayleigh}.

\subsection{Canonical reduction and spin-reflection positivity}\label{subsec:canonical-rp}

Let \(G\) be a forward-connected bipartite lattice on a finite set \(X\) with even cardinality \(V = \abs{X}\) and an involution \(p : X \to X\) reversing the sublattice sign, \(\varepsilon_{p(i)} = -\varepsilon_i\) (vertices \(i\) and \(p(i)\) need not be lattice neighbors). On every even square torus \(\Lambda_\ell\) (\(\ell \ge 2\)), forward connectivity follows by iterating positive steps \(e_1, e_2\) modulo \(\ell\), and sending \(i \mapsto i + e_1\) when \(\varepsilon_i = +1\) and \(i \mapsto i - e_1\) when \(\varepsilon_i = -1\) defines a sign-reversing involution.

Because the canonical half-filled subspace \(\mathcal H_{\mathrm{half}} := \{\psi \in \mathcal H_X : (N_\uparrow + N_\downarrow)\psi = V\psi\}\) is finite-dimensional and nonempty (as \(\abs{X} = V \le 2V\)), the continuous real functional \(\psi \mapsto \re\langle \psi, H_G(t,u)\psi\rangle\) attains its minimum \(E_0\) on the unit sphere of \(\mathcal H_{\mathrm{half}}\). Since the orthogonal projection \(P_{\mathrm{half}}\) onto \(\mathcal H_{\mathrm{half}}\) commutes with \(H_G(t,u)\), every minimizer \(\psi\) satisfies \(P_{\mathrm{half}}(H_G(t,u) - E_0)P_{\mathrm{half}} \ge 0\) and therefore obeys the full eigenvalue equation \(H_G(t,u)\psi = E_0 \psi\) on \(\mathcal H_X\).

\begin{lemma}[Weight reduction to spin balance]\label{lem:weight-reduction}
Let \(V = \abs{X}\) be even, and let \(\xi \in \mathcal H_{\mathrm{half}}\) be an eigenstate of \(N_\uparrow\) with integer weight \(m := N_\uparrow - V/2 \in \Z\). Then
\begin{equation}\label{eq:ladder-norm}
  \norm{T^- \xi}^2 - \norm{T^+ \xi}^2 = 2m\,\norm{\xi}^2.
\end{equation}
Consequently:
\begin{enumerate}
  \item The ground-state energy of \(H_G(t,u)\) on \(\mathcal H_{\mathrm{half}}\) equals its minimum over the spin-balanced subspace \(\mathcal H_{\mathrm{bal}} := \{\psi \in \mathcal H_X : N_\uparrow \psi = N_\downarrow \psi = (V/2)\psi\}\).
  \item If every minimizer in \(\mathcal H_{\mathrm{bal}}\) is a spin singlet, then every minimizer in \(\mathcal H_{\mathrm{half}}\) belongs to \(\mathcal H_{\mathrm{bal}}\) and is a spin singlet.
\end{enumerate}
\end{lemma}

\begin{proof}
Since \([T^+, T^-] = N_\uparrow - N_\downarrow = 2(N_\uparrow - V/2)\) on \(\mathcal H_{\mathrm{half}}\) and \((T^+)^\dagger = T^-\), taking expectations in \(\xi\) gives~\eqref{eq:ladder-norm}. Since \(H_G(t,u)\) commutes with both \(N_\uparrow\) and \(T^\pm\), decomposing any canonical ground state into weight eigenspaces \(\xi_m\) produces eigenstates of \(H_G(t,u)\) with the same eigenvalue \(E_0\). If \(m > 0\) and \(\xi_m \ne 0\),~\eqref{eq:ladder-norm} forces \(T^- \xi_m \ne 0\); stepping down \(m\) times yields a nonzero vector in \(\mathcal H_{\mathrm{bal}}\) of energy \(E_0\) whose final step \(\zeta = T^- \eta\) satisfies \(T^+ \zeta = T^+ T^- \eta \ne 0\) (since \(T^- \eta \ne 0 \implies T^+ T^- \eta \ne 0\)), hence is not a singlet. The case \(m < 0\) is symmetric using \(T^+\). Thus the minimum energy is always attained in \(\mathcal H_{\mathrm{bal}}\), and if all balanced minimizers are singlets, every weight component with \(m \ne 0\) must vanish.
\end{proof}

Now fix \(t > 0\), \(U > 0\), and choose the canonical spin-grouped mode ordering \(o_{\mathrm{spin}}\) in which all spin-up modes precede all spin-down modes in the same site order. Following Lieb~\cite{Lieb1989}, represent any vector \(\psi \in \mathcal H_X\) by the matrix \(W(\psi)\) indexed by single-spin configurations \(\sigma, \tau \in \{0,1\}^X\) with entries \(W_{\sigma\tau} = \psi(\sigma, \tau)\). A vector lies in \(\mathcal H_{\mathrm{bal}}\) precisely when \(W\) is supported on the block \(\mathcal B\) where \(\abs{\sigma} = \abs{\tau} = V/2\). Let \(K := -t \sum_{i,a} (E_{i,i_a} + E_{i_a,i})\) be the real symmetric single-species hopping matrix and \(D_i\) the single-species occupation projector at site \(i\). Because down-spin bilinears carry two parity factors from the preceding up-spin modes that cancel identically, the attractive eigenvalue equation \(H_G(t,-U)\psi = E_0 \psi\) on \(\mathcal H_{\mathrm{bal}}\) reads
\begin{equation}\label{eq:lieb-matrix}
  \mathcal L(W) := K W + W K - U \sum_{i \in X} D_i W D_i - E_0 W = 0,
\end{equation}
and the variational principle gives \(\re\Tr(W^\dagger \mathcal L(W)) \ge 0\) for every matrix \(W\) supported on \(\mathcal B\), with equality if and only if \(\mathcal L(W) = 0\).

\begin{proposition}[Spin-reflection positivity and kernel irreducibility]\label{prop:rp-irred}
Assume \(G\) is forward-connected, \(V = \abs{X}\) is even, and \(t, U > 0\).
\begin{enumerate}
  \item Every Hermitian solution \(W = W^\dagger\) of~\eqref{eq:lieb-matrix} supported on \(\mathcal B\) admits a positive-negative decomposition \(W = A - B\) with \(A, B \ge 0\), \(AB = BA = 0\), both supported on \(\mathcal B\), satisfying \(\mathcal L(A) = \mathcal L(B) = 0\).
  \item Every nonzero positive semidefinite solution \(A \ge 0\) of~\eqref{eq:lieb-matrix} supported on \(\mathcal B\) is strictly positive definite on the balanced subspace \(\operatorname{span}\{\sigma : \abs{\sigma} = V/2\}\).
  \item Consequently, for any nonnegative weight function \(w : \{0,1\}^X \to [0,\infty)\) that is strictly positive on at least one balanced configuration (\(\abs{\sigma} = V/2\)), the linear functional
  \begin{equation}\label{eq:detect-functional}
    T_w(W) := \sum_{\sigma \in \{0,1\}^X} w(\sigma)\, W_{\sigma\sigma}
  \end{equation}
  is injective on the space of solutions of~\eqref{eq:lieb-matrix} supported on \(\mathcal B\). In particular, the attractive ground space in \(\mathcal H_{\mathrm{bal}}\) is one-dimensional.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), functional calculus decomposes \(W = A - B\) with \(A, B \ge 0\), \(AB = 0\), and \(A, B\) supported on \(\mathcal B\). Since \(\mathcal L(W) = 0\) implies \(\mathcal L(A) = \mathcal L(B)\), we compute
\[
  0 \le \re\Tr(A \mathcal L(A))
  = \re\Tr(A \mathcal L(B))
  = -U \sum_{i \in X} \re\Tr\bigl(A D_i B D_i\bigr) \le 0,
\]
using \(AB = BA = 0\) to drop the \(K\) and \(E_0\) terms and cyclic positivity \(\Tr(A^{1/2} D_i B D_i A^{1/2}) \ge 0\) for \(U > 0\). Hence \(\re\Tr(A\mathcal L(A)) = \re\Tr(B\mathcal L(B)) = 0\), so \(\mathcal L(A) = \mathcal L(B) = 0\).

For~(2), suppose \(A \ge 0\) satisfies \(\mathcal L(A) = 0\) and \(Av = 0\) for some balanced vector \(v\). Then \(0 = v^\dagger \mathcal L(A) v = -U \sum_i (D_i v)^\dagger A (D_i v)\), forcing \(D_i v \in \ker A\) for every \(i \in X\), and then \(\mathcal L(A) v = 0\) gives \(Kv \in \ker A\). For any adjacent sites \(i \ne j\) joined by \(m_{ij} > 0\) directed bonds, the nested commutator \([D_i, [D_j, K]]\) equals \(+t\,m_{ij} B\) with \(B := E_{ij} + E_{ji}\) (nonzero since \(t > 0\)), and \(E_{ij} = \frac{1}{2}(B + [D_i, B])\) extracts the directed single-species transfer operator \(E_{ij}\). By forward connectivity of \(G\) and the Lie bracket \([E_{ij}, E_{jk}] = E_{ik}\) (\(i \ne k\)), \(\ker A\) is invariant under all \(E_{ij}\) and all \(D_i\). If \(v\) has a nonzero amplitude on some balanced configuration \(\sigma_0\), strong induction on the Hamming distance moves particles into vacancies one step at a time using \(E_{ij}\) (whose Jordan--Wigner sign is nonzero) to reach any balanced configuration \(\sigma\), and applying the site projections \(D_i\) or \(1 - D_i\) isolates the basis vector \(\sigma \in \ker A\). Thus every balanced basis vector lies in \(\ker A\), forcing \(A = 0\).

For~(3), if \(W = A - B\) is a Hermitian solution, \(AB = 0\) and~(2) prevent both \(A\) and \(B\) from being nonzero, so \(W\) is either \(0\), strictly positive definite on balanced configurations, or strictly negative definite there; hence \(T_w(W) = 0\) forces \(W = 0\). Applying this to \(W + W^\dagger\) and \(\ii(W - W^\dagger)\) yields injectivity of \(T_w\) on all complex solutions, bounding the solution dimension by \(1\).
\end{proof}

\subsection{Partial particle-hole duality and singlet uniqueness}\label{subsec:shiba-singlet}

For any mode ordering \(o\), define the unitary partial particle--hole (Shiba) operator \(J\) on \(\mathcal H_X\) acting as the identity on spin-up modes and performing a sign-staggered bit flip with mode-order phases on spin-down modes~\cite{Shiba1972}:
\begin{equation}\label{eq:shiba-action}
  J^\dagger c_{i\uparrow} J = c_{i\uparrow},
  \qquad
  J^\dagger c_{i\downarrow} J = \varepsilon_i c_{i\downarrow}^\dagger.
\end{equation}
Because \(\varepsilon_{i_a} = -\varepsilon_i\), the hopping term in~\eqref{eq:H-def} is invariant under conjugation by \(J\), while \(J^\dagger n_{i\downarrow} J = 1 - n_{i\downarrow}\) reverses the sign of the on-site interaction:
\begin{equation}\label{eq:shiba-H}
  J^\dagger H_G(t, -U) J = H_G(t, U) - U N_\uparrow.
\end{equation}
Moreover, \(J\) maps \((N_\uparrow, N_\downarrow)\) to \((N_\uparrow, V - N_\downarrow)\), so it preserves the spin-balanced subspace \(\mathcal H_{\mathrm{bal}}\) and shifts energy there by the constant \(-U V/2\). On macroscopic observables, \(J\) conjugates the attractive pseudospin identically onto the repulsive staggered magnetization:
\begin{equation}\label{eq:shiba-obs}
  J^\dagger \Delta_i J = \varepsilon_i S_i^-,
  \qquad
  J^\dagger D J = M^-,
  \qquad
  J^\dagger C J = 2 M^z,
  \qquad
  J^\dagger \Pi(a) J = M(a),
\end{equation}
and maps the total \(\eta\)-lowering operator \(\eta^- := \sum_{i \in X} \varepsilon_i \Delta_i\) to \(T^-\), i.e., \(J^\dagger \eta^- J = T^-\).

\begin{theorem}[Singlet symmetry and phase uniqueness in arbitrary mode orderings]\label{thm:lieb-singlet}
Let \(G\) be a forward-connected bipartite lattice with even cardinality \(V = \abs{X}\) and a sign-reversing involution \(p : X \to X\), let \(o\) be any injective mode ordering, and let \(t, U > 0\). Then every canonical half-filled ground state \(v\) of \(H_G(t,U)\) and every canonical half-filled ground state \(w\) of \(H_G(t,-U)\) is a spin singlet and is unique up to a global complex phase. Furthermore, for every operator \(A\) on \(\mathcal H_X\),
\begin{equation}\label{eq:transfer-A}
  \langle w, A w\rangle = \langle v, J^\dagger A J v\rangle.
\end{equation}
\end{theorem}

\begin{proof}
Any two mode orderings \(o\) and \(o_{\mathrm{spin}}\) are intertwined by a signed-permutation unitary \(U_o\) preserving all bilinears \(E_{ij}^{ss'}\), the Hamiltonian, \(T^\pm\), and the conjugation action of \(J\) on observables, so it suffices to work in \(o_{\mathrm{spin}}\). Let \(\psi \in \mathcal H_{\mathrm{bal}}\) be a balanced minimizer. Consider \(\phi := T^- T^+ \psi \in \mathcal H_{\mathrm{bal}}\), which satisfies the same eigenvalue equation as \(\psi\).

On the attractive side (\(H_G(t,-U)\)), every diagonal configuration \((\sigma, \sigma)\) has only empty or doubly occupied sites and is therefore annihilated by \(T^+ = (T^-)^\dagger\), so all diagonal entries of \(W(\phi)\) vanish. Hence \(T_w(W(\phi)) = 0\) for any balanced weight \(w\), so Proposition~\ref{prop:rp-irred}(3) forces \(\phi = 0\). On the repulsive side (\(H_G(t,U)\)),~\eqref{eq:shiba-H} implies that \(J\phi \in \mathcal H_{\mathrm{bal}}\) solves~\eqref{eq:lieb-matrix} and satisfies \(J\phi = \eta^- J (T^+ \psi)\). Choose the involution weight
\[
  w_p(\sigma) := \mathbf{1}\bigl\{\sigma(p(i)) = 1 - \sigma(i)\;\text{ for all } i \in X\bigr\},
\]
which is strictly positive on the balanced configuration occupying the positive sublattice. Evaluating~\eqref{eq:detect-functional} on \(W(\eta^- \xi)\) for any \(\xi\) yields a sum over pairs \((\sigma, i)\) with \(\sigma(i) = 0\) of terms \(w_p(\sigma)\varepsilon_i (-1)^{\abs{\sigma}} W_{\sigma+i,\sigma+i}(\xi)\), since the Jordan--Wigner signs from the two identical spin species square to \(1\). Whenever \(w_p(\sigma) \ne 0\) and \(\sigma(i) = 0\), we have \(\sigma(p(i)) = 1\); exchanging the bits at \(i\) and \(p(i)\) while replacing \(i\) by \(p(i)\) preserves \(w_p(\sigma)\), \(\abs{\sigma}\), and \(\sigma + i\) while flipping \(\varepsilon_i \mapsto \varepsilon_{p(i)} = -\varepsilon_i\), so \(T_{w_p}(W(\eta^-\xi)) = 0\) identically. Proposition~\ref{prop:rp-irred}(3) again gives \(J\phi = 0\), hence \(\phi = 0\).

In both cases, \(T^- T^+ \psi = 0\) forces \(T^+ \psi = 0\), and~\eqref{eq:ladder-norm} at \(m = 0\) then gives \(T^- \psi = 0\). By Lemma~\ref{lem:weight-reduction}(2), every canonical half-filled ground state is spin-balanced and a spin singlet. Uniqueness up to a global phase follows immediately from Proposition~\ref{prop:rp-irred}(3) on the attractive side and transfers to the repulsive side via \(J\). Because \(J v\) is then a normalized attractive ground state, uniqueness forces \(w = z J v\) for some \(\abs{z} = 1\), yielding~\eqref{eq:transfer-A}.
\end{proof}

\subsection{Spectral identities across repulsive and attractive signs}\label{subsec:spectral-ids}

We now collect the exact finite-volume identities linking the repulsive and attractive ground states, including both bond conventions on the minimal \(2 \times 2\) torus (the finite-volume relation \(p = \frac{2}{3} q\) on even square tori was also noted in~\cite[Corollary~1.8]{Mishra2026}; here we establish it together with all ordered pseudospin word identities and spectral-law uniqueness directly from Theorem~\ref{thm:lieb-singlet}).

\begin{lemma}[Uniqueness of finite-support spectral laws]\label{lem:spectral-unique}
If \(\mu\) and \(\nu\) are spectral laws of \(A\) in \(\psi\) and \(B\) in \(\phi\), respectively, and \(\re\langle \psi, A^k \psi\rangle = \re\langle \phi, B^k \phi\rangle\) for every \(k \in \Nat\), then \(\mu = \nu\).
\end{lemma}

\begin{proof}
Both \(\mu\) and \(\nu\) are supported on a common finite set \(S \subset \R\) (the union of the eigenvalues of \(A\) and \(B\)) and agree on all polynomials. For any Borel set \(B_0 \subset \R\), Lagrange interpolation constructs a real polynomial \(P\) matching \(\mathbf{1}_{B_0}\) on \(S\), whence \(\mu(B_0) = \int P\,\mathrm d\mu = \int P\,\mathrm d\nu = \nu(B_0)\).
\end{proof}

\begin{theorem}[Exact finite-volume condensate and spectral identities]\label{thm:finite-identities}
Under the hypotheses of Theorem~\ref{thm:lieb-singlet}, let \(v\) and \(w\) be canonical half-filled ground states of \(H_G(t,U)\) and \(H_G(t,-U)\). Then:
\begin{enumerate}
  \item \(q_G(v) = 3\,\re\langle v, (M^z)^2 v\rangle \in [0, 3/4]\) and \(p_G(w) = \frac{2}{3} q_G(v)\) (with \(p_G(w) \in \R\)).
  \item For every finite list \(a_1, \dots, a_m \in \R^3\), \(\langle w, \Pi(a_1)\cdots\Pi(a_m) w\rangle = \langle v, M(a_1)\cdots M(a_m) v\rangle\).
  \item For every unit axis \(a \in S^2\), the diagonal spectral measure \(\mu_z\) of \(M^z\) in \(v\) is simultaneously the unique spectral law of \(M(a)\) in \(v\) and of \(\Pi(a)\) in \(w\). Likewise, the pushforward of \(\mu_z\) under \(x \mapsto 2x\) is the unique spectral law of \(C\) in \(w\).
\end{enumerate}
\end{theorem}

\begin{proof}
Writing \(M^\pm = M^x \pm \ii M^y\), the commutation relations \([T^+, M^z] = -M^+\) and \([T^+, M^-] = 2 M^z\), combined with \(T^\pm v = 0\), imply \(\langle v, [T^+, B] v\rangle = 0\) for \(B = M^z M^-\) and \(B = M^- M^z\), giving \(\langle v, M^+ M^- v\rangle = \langle v, M^- M^+ v\rangle = 2\langle v, (M^z)^2 v\rangle\). Since \((M^x)^2 + (M^y)^2 = \frac{1}{2}(M^+ M^- + M^- M^+)\), we obtain \(q_G(v) = 3\re\langle v, (M^z)^2 v\rangle\). By~\eqref{eq:shiba-obs} and~\eqref{eq:transfer-A},
\[
  p_G(w)
  = \langle w, D^\dagger D w\rangle
  = \langle v, M^+ M^- v\rangle
  = 2\langle v, (M^z)^2 v\rangle
  = \frac{2}{3} q_G(v),
\]
and since the eigenvalues of \(M^z\) lie in \([-1/2, 1/2]\), \(q_G(v) \in [0, 3/4]\). Identity~(2) follows immediately from~\eqref{eq:transfer-A} and \(J^\dagger \Pi(a) J = M(a)\).

For~(3), let \(A_{\mathrm{rot}} := (T^+ - T^-)/2\) and \(B_{\mathrm{rot}} := \ii(N_\uparrow - N_\downarrow)/2\). Both operators are skew-Hermitian and annihilate the singlet \(v\), so for any Euler angles \((\theta, \varphi)\) the unitary \(U_{\theta,\varphi} := e^{\theta A_{\mathrm{rot}}} e^{\varphi B_{\mathrm{rot}}}\) fixes \(v\) and conjugates \(M^z\) to \(M(a)\) for the corresponding unit vector \(a \in S^2\). Because \(M^z\) is already diagonal in the occupation basis with eigenvalues \(z(\sigma) = V^{-1}\sum_i \varepsilon_i (\sigma_{i\uparrow} - \sigma_{i\downarrow})/2\), its Born law \(\mu_z\) is also a spectral law of \(M(a) = U_{\theta,\varphi}^\dagger M^z U_{\theta,\varphi}\) in \(v\), and by~\eqref{eq:shiba-obs} and~\eqref{eq:transfer-A} it transfers via \(J\) to a spectral law of \(\Pi(a)\) in \(w\). Uniqueness follows from Lemma~\ref{lem:spectral-unique}, and the staggered-charge law follows from \(J^\dagger C J = 2 M^z\).
\end{proof}

\begin{proposition}[Single-bond versus double-bond convention at \(\ell = 2\)]\label{prop:small-torus}
On the \(2 \times 2\) periodic torus \(\Lambda_2\), let \(K_4 := \sum_{b \in \{0,1\}} \sum_{s \in \{\uparrow,\downarrow\}} \bigl(E_{(0,b),(1,b)}^{ss} + E_{(1,b),(0,b)}^{ss} + E_{(b,0),(b,1)}^{ss} + E_{(b,1),(b,0)}^{ss}\bigr)\) count each of the four undirected nearest-neighbor edges once. Then the positive-link Hamiltonian~\eqref{eq:H-def} satisfies \(H_2(t/2, u) = -t K_4 + u D_{\mathrm{occ}}\). In particular, for any \(t, U > 0\) and any canonical half-filled ground states \(v, w\) of \(-t K_4 \pm U D_{\mathrm{occ}}\), the exact identity \(p_2(w) = \frac{2}{3} q_2(v)\) holds identically.
\end{proposition}

\begin{proof}
Direct enumeration of the four sites of \(\Lambda_2\) shows that the hopping sum in~\eqref{eq:H-def} equals \(2 K_4\), so substituting \(t \mapsto t/2 > 0\) recovers \(-t K_4 + u D_{\mathrm{occ}}\) and Theorem~\ref{thm:finite-identities}(1) applies verbatim.
\end{proof}

\section{The Heisenberg Limit and Mesoscopic Windows}\label{sec:heisenberg}

This section establishes the infinite-volume spin classification (Theorem~\ref{thm:main-heisenberg}) and links the electronic ground state directly to the spin-\(1/2\) Heisenberg antiferromagnet at finite volume via a second-order Schrieffer--Wolff variational comparison and mesoscopic window propagation.

\subsection{Unique isotropic Heisenberg minimizer}\label{subsec:unique-heis}

To pass between the physical Heisenberg energy density \(e_{\mathrm{H}}(\omega)\) in~\eqref{eq:spin-energy} and the sublattice-gauged XXZ energy density \(e_{\mathrm{XXZ}}(\omega)\) in~\eqref{eq:xxz-energy} without losing translation invariance on non-symmetric competitors \(\omega \in \TI\), define the checkerboard gauge map \((G\omega)(w) := \bigl(\prod_{(i,c)\in w} \varepsilon_i\bigr)\omega(w)\) and the parity-symmetrized translation-preserving twist
\begin{equation}\label{eq:translate-gauge}
  \tau_{\mathrm{g}}(\omega) := G\Bigl(\frac{\omega + \Phi_{-1}\omega}{2}\Bigr),
\end{equation}
where \(\Phi_{-1}\) multiplies every ladder operator by \(-1\) (a \(\pi\) rotation around the \(z\) axis). Because \(\Phi_{-1}\)-invariant states acquire no sign under single-site translations after checkerboard gauging, \(\tau_{\mathrm{g}}\) maps \(\TI\) into \(\TI\), satisfies \(\tau_{\mathrm{g}}(\omega) = G\omega\) on every \(z\)-rotation-invariant (in particular, isotropic) state, leaves all diagonal correlations \(n_0, n_0 n_{e_a}\) invariant, and flips the sign of nearest-neighbor hopping \(\re\omega(b_0^+ b_{e_a}^-)\). Consequently, for every \(\omega \in \TI\),
\begin{equation}\label{eq:energy-shift}
  e_{\mathrm{XXZ}}(\tau_{\mathrm{g}}\omega) = e_{\mathrm{H}}(\omega) - \frac{1}{2},
  \qquad
  e_{\mathrm{H}}(\tau_{\mathrm{g}}\omega) = e_{\mathrm{XXZ}}(\omega) + \frac{1}{2}.
\end{equation}
Hence \(\tau_{\mathrm{g}}\) maps Heisenberg minimizers into gauged XXZ minimizers and vice versa (note that \(\tau_{\mathrm{g}}\) annihilates odd-length words, so XXZ minimizers carrying a nonzero transverse expectation \(\re\omega(b_0^- + b_0^+) \ne 0\) do not lie in its range), and identifies variational minimizers over \(\TI\) with states attaining the periodic-torus limiting ground-state energy density \(e_* := \lim_{\ell\to\infty} e_\ell\).

\begin{proposition}[Certified bounds on the order radius]\label{prop:radius-bounds}
The physical staggered-magnetization radius \(R = M/2\) defined in~\eqref{eq:M-R-def} satisfies
\begin{equation}\label{eq:radius-bounds}
  \frac{9}{100} \le R \le \frac{1}{2},
  \qquad
  R^2 \ge \frac{81}{10000},
  \qquad
  \frac{R^2}{3} \ge \frac{27}{10000},
  \qquad
  \frac{2}{3} R^2 \ge \frac{54}{10000}.
\end{equation}
\end{proposition}

\begin{proof}
The upper bound \(R \le 1/2\) follows directly from the definition of \(M\) in~\eqref{eq:M-R-def}: in any state \(\omega \in \TI\), rotating the \(x\)-spin operator \(S_0^x = \frac{1}{2}(b_0^+ + b_0^-)\) into \(S_0^z = n_0 - \frac{1}{2}\) gives \(\re\omega(b_0^- + b_0^+) \le 1\), hence \(M \le 1\) and \(R = M/2 \le 1/2\). Positivity of the two-dimensional isotropic spin-\(1/2\) Heisenberg staggered magnetization was first established rigorously via a bootstrap proof in~\cite{Chadha2026} (giving a single-component lower bound \(m_x^2 \ge 7.63 \times 10^{-4}\)); the sharpened lower bound \(R^2 \ge 81/10000\) (\(M \ge 9/50\) in Pauli units, \(R^2/3 \ge 27/10000\)) used here is certified directly by the isotropic reflection-positivity cluster-certificate bound of the companion square-lattice XXZ formalization~\cite{SquareXXZLean}, from which \(R > 0\) and the remaining inequalities in~\eqref{eq:radius-bounds} follow immediately.
\end{proof}

From the companion square-lattice XXZ classification~\cite{SquareXXZLean}, every gauged XXZ minimizer \(\nu \in \TI\) at \((1/2, 1, 2)\) obeys the isotropic sum rule \(\rho_{\mathrm{cond}}(\nu) + b_Z(\nu) = R^2\) (where \(\rho_{\mathrm{cond}}\) is the unstaggered transverse condensate density and \(b_Z\) is the staggered longitudinal Bragg weight). Moreover, there exists a single common continuous family of local directional states \(F : S^2 \to \mathcal S_{\mathrm{loc}}\) (not required to be individually single-site translation invariant) such that: (i)~every gauged XXZ minimizer \(\nu \in \TI\) admits a mixture representation \(\nu = \int_{S^2} F(d)\,\mathrm dp(d)\) for a Borel probability measure \(p\) on \(S^2\); (ii)~each component \(F(d)\) carries staggered longitudinal magnetization \(\varepsilon_x(\re F(d)(n_x) - 1/2) = R\,d_3\) for all \(x \in \Z^2\); (iii)~for \(R > 0\), the mixture map \(p \mapsto \int_{S^2} F(d)\,\mathrm dp(d)\) is injective; and (iv)~\(F\) is equivariant under all meridian tilts and axial quarter-turns.

\begin{theorem}[Unique isotropic Heisenberg minimizer and window moments]\label{thm:unique-heis}
On the square lattice \(\Z^2\):
\begin{enumerate}
  \item There exists a unique \(SU(2)\)-isotropic translation-invariant Heisenberg energy-density minimizer \(\omega_* \in \TI\). Moreover, \(\omega_*\) possesses full lattice-reflection, axis-exchange, and time-reversal symmetry, and is therefore the unique minimizer possessing isotropy together with these discrete symmetries.
  \item The single-component two-point function \(\re\omega_*(S_0^x S_i^x)\) admits a finite Borel spectral measure \(\mu_*\) on \(\T^2\) satisfying \(\mu_*(\T^2) = 1/4\) and \(\mu_*(\{(-1,-1)\}) = R^2/3\); in particular, \(\mathcal W_{\mathrm{Bragg}} = \{R^2/3\}\) and \(\gamma_- = \gamma_+ = R^2/3\).
  \item Under the checkerboard gauge, \(G\omega_* = \int_{S^2} F(d)\,\mathrm d\sigma_{S^2}(d)\), where \(\sigma_{S^2}\) is the unique rotation-invariant Borel probability measure on \(S^2\) (normalized surface area).
  \item For every finite nonempty set \(F \subset \Z^2\), let \(V_F(\sigma) := \abs{F}^{-1}\sum_{i\in F} \varepsilon_i(\sigma_i - 1/2)\) be the staggered \(z\)-spin average on \(F\), and let \(m_k(\omega_*; F)\) denote the \(k\)-th moment of \(V_F\) under the diagonal law of \(\omega_*\) on \(F\). Then along growing \(m \times m\) squares \(Q_m := \{0, \dots, m-1\}^2\),
  \begin{equation}\label{eq:heis-window-moments}
    \lim_{m\to\infty} m_k(\omega_*; Q_m) = u_k(R)
    \qquad \forall k \in \Nat.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Existence of a fully symmetric (isotropic, reflection-, axis-exchange-, and time-reversal-invariant) minimizer \(\omega_*\) follows by averaging any minimizer (obtained from compactness of \(\TI\)) over these symmetries. For any isotropic minimizer \(\omega\),~\eqref{eq:energy-shift} shows that \(G\omega\) is a gauged XXZ minimizer; isotropy yields \(\rho_{\mathrm{cond}}(G\omega) = 2 b_Z(\omega)\), so the sum rule \(\rho_{\mathrm{cond}}(G\omega) + b_Z(G\omega) = R^2\) and gauge invariance \(b_Z(G\omega) = b_Z(\omega)\) force \(b_Z(\omega) = R^2/3\). Since the single-component correlation kernel \(i \mapsto \re\omega(S_0^z S_i^z)\) is positive definite with value \(1/4\) at \(i = 0\) and equals \(\re\omega(S_0^x S_i^x)\) by isotropy, Bochner's theorem~\cite[\S1.4.3]{Rudin1962} supplies a spectral measure \(\mu\) on \(\T^2\) of total mass \(1/4\) whose atom at \(Q = (-1,-1)\) equals \(\lim_{m\to\infty} m_2(\omega; Q_m) = b_Z(\omega) = R^2/3\).

For uniqueness, decompose \(G\omega = \int_{S^2} F(d)\,\mathrm dp(d)\) using the common family \(F : S^2 \to \mathcal S_{\mathrm{loc}}\). Because \(F\) is equivariant under all meridian tilts and axial quarter-turns and the mixture map \(p \mapsto \int_{S^2} F(d)\,\mathrm dp(d)\) is injective for \(R > 0\), isotropy of \(\omega\) forces \(p\) to be invariant under all meridian tilts and axial quarter-turns, hence under every \(O \in O(3)\); in particular, the pushforward of \(p\) by \(d \mapsto R\langle a, d\rangle\) has moments \(u_k(R)\) for every unit axis \(a \in S^2\). Let \(p, q\) be any two Borel probability measures on \(S^2\) whose one-axis projections all have moments \(u_k(R)\). By homogeneity, \(\int_{S^2} (R\langle a, d\rangle)^k\,\mathrm dp = \int_{S^2} (R\langle a, d\rangle)^k\,\mathrm dq\) for all \(a \in \R^3\) and \(k \in \Nat\). Polarizing this multilinear identity via directional derivatives (Lemma~\ref{lem:polarize}) shows that \(p\) and \(q\) agree on every finite product \(\prod_{j=1}^m (R\langle a_j, d\rangle)\). Because \(R > 0\), the subalgebra generated by \(\{d \mapsto R\langle a, d\rangle : a \in \R^3\}\) separates points on the compact sphere \(S^2\) and is therefore uniformly dense in \(C(S^2)\) by the Stone--Weierstrass theorem, forcing \(p = q = \sigma_{S^2}\). Thus \(G\omega = \int_{S^2} F(d)\,\mathrm d\sigma_{S^2}(d)\) is independent of the isotropic minimizer \(\omega\), and applying \(G^2 = \Id\) proves \(\omega = \omega_*\).

Finally, for~(4), every local component \(F(d) \in \mathcal S_{\mathrm{loc}}\) has mean \(\E_{F(d)}[V_F] = R d_3\) and satisfies \(\abs{V_F} \le 1/2 \le 1\). The elementary Lipschitz bound \(\abs{x^k - y^k} \le k\abs{x - y}\) on \([-1,1]\) and Cauchy--Schwarz yield
\[
  \bigl(m_k(F(d); F) - (R d_3)^k\bigr)^2 \le k^2 \bigl(m_2(F(d); F) - (R d_3)^2\bigr).
\]
Integrating over \(d \in S^2\) with respect to \(\sigma_{S^2}\) and applying Jensen's inequality gives
\begin{equation}\label{eq:mixture-variance}
  \bigl(m_k(\omega_*; F) - u_k(R)\bigr)^2 \le k^2 \bigl(m_2(\omega_*; F) - u_2(R)\bigr),
\end{equation}
since \(G\) preserves diagonal window moments. As \(m \to \infty\), \(m_2(\omega_*; Q_m) \to b_Z(\omega_*) = R^2/3 = u_2(R)\), so~\eqref{eq:mixture-variance} forces \(m_k(\omega_*; Q_m) \to u_k(R)\) for every \(k \in \Nat\).
\end{proof}

\subsection{Second-order variational comparison and charge defects}\label{subsec:variational}

Fix an even torus \(\Lambda_\ell\) with \(\ell \ge 4\), volume \(V = \ell^2\), and positive couplings \(t, U > 0\) with dimensionless ratio \(\rho := t/U\). Write the electronic Hamiltonian~\eqref{eq:H-def} as \(H_\ell(t, U) = U(D_{\mathrm{occ}} - \rho T)\), where \(T = \sum_e T_e\) sums the hopping \(T_e = \sum_{s \in \{\uparrow,\downarrow\}} (E_{ij}^{ss} + E_{ji}^{ss})\) over the \(2V\) positive-direction nearest-neighbor bonds \(e = (i, j)\). Define the local charge-defect (empty or doubly occupied) and single-occupancy projectors
\begin{equation}\label{eq:defect-proj}
  F_i := 1 - n_{i\uparrow} - n_{i\downarrow} + 2 n_{i\uparrow} n_{i\downarrow},
  \qquad
  P_i := 1 - F_i,
\end{equation}
so that \(\sum_i F_i = V - (N_\uparrow + N_\downarrow) + 2 D_{\mathrm{occ}}\), and on every half-filled state \(\psi\) the mean defect density is \(\delta := V^{-1}\sum_i \langle \psi, F_i \psi\rangle = 2\langle \psi, D_{\mathrm{occ}} \psi\rangle / V\). For a canonical ground state \(v\) of \(H_\ell(t,U)\), uniqueness (Theorem~\ref{thm:lieb-singlet}) enforces translation invariance of expectations, so \(\langle v, F_i v\rangle = \delta\) at every site \(i \in \Lambda_\ell\).

To isolate the virtual hopping processes mediating superexchange~\cite{Takahashi1977,MacDonald1988,Bravyi2011}, set \(P_e := P_i P_j\) on each bond \(e = (i,j)\) and decompose
\begin{equation}\label{eq:sw-decomp}
  Y_e := T_e P_e,
  \qquad
  C_e := Y_e + Y_e^\dagger,
  \qquad
  A_e := Y_e - Y_e^\dagger,
  \qquad
  W_e := T_e - C_e = (1 - P_e) T_e (1 - P_e),
\end{equation}
with sums \(C := \sum_e C_e\), \(A := \sum_e A_e\), \(W := \sum_e W_e\). Because each hopping event exchanges single occupancy and charge defects at both endpoints, \(F_i T_e = T_e P_i\), yielding exact operator identities on the full Fock space:
\begin{equation}\label{eq:sw-comm}
  [D_{\mathrm{occ}}, A] = C,
  \qquad
  A^\dagger = -A,
  \qquad
  [N_\uparrow + N_\downarrow, A] = 0.
\end{equation}
Moreover, the one-parameter unitary flow \(U_s := \exp(s A)\) preserves particle number, and locality of the bond operators bounds the iterated commutators for \(B \in \{T, C\}\) uniformly in the volume:
\begin{equation}\label{eq:comm-bound}
  \norm{[[B, A], A]} \le 524288\, V.
\end{equation}

To compare the electronic state directly with the pure spin-\(1/2\) Hilbert space \(\mathcal H_{\Lambda_\ell}^{\mathrm{spin}}\), introduce the auxiliary spin operators \(B_i^z := n_{i\uparrow} - \frac{1}{2}\) and \(B_i^+ := S_i^+ + \varepsilon_i \Delta_i^\dagger\), \(B_i^- := (B_i^+)^\dagger\). On singly occupied sites \(B_i^\alpha\) coincides identically with the physical spin \(S_i^\alpha\), while on empty/doubly occupied sites \(B_i^\pm\) acts as a faithful spin-\(1/2\) algebra on the charge doublet. Composing the mode-reordering unitary to site-grouped order with a site-by-site controlled unitary yields a decoding unitary \(V_{\mathrm{dec}}\) on \(\mathcal H_\ell\) that conjugates \(B_i^\pm\) to the unsigned spin-up ladder operators \(b_{i,\uparrow}^\pm\) while pulling back the spin-down occupancy projector to \(P_i\); thus any normalized spin wavefunction \(\xi \in \mathcal H_{\Lambda_\ell}^{\mathrm{spin}}\) embeds as a purely singly occupied half-filled vector \(\phi_\xi := V_{\mathrm{dec}}^\dagger(\xi \otimes \lvert \downarrow \text{ all } 1\rangle)\) whose auxiliary-spin expectations match \(\xi\) identically. Conversely, tracing out the charge-defect bits of \(V_{\mathrm{dec}} v\), averaging over torus translations, and pulling back along the torus projection \(\pi_\ell : \Z^2 \to \Lambda_\ell\) defines a translation-invariant bounded word functional \(\omega_v\) (and similarly \(\omega_{v_{\mathrm{rot}}}\) for the reverse-rotated state \(v_{\mathrm{rot}} := e^{-\rho A} v\)). Let \(e_\ell\) denote the minimum per-site Heisenberg energy density on \(\Lambda_\ell\).

\begin{proposition}[Defect density and quadratic energy-excess bounds]\label{prop:variational}
Let \(\ell \ge 4\) be even, \(t, U > 0\), \(\rho = t/U\), and let \(v\) be a canonical half-filled ground state of \(H_\ell(t, U)\).
\begin{enumerate}
  \item \emph{Coarse and sharpened defect bounds.} For all \(\rho > 0\), \(\delta \le 16 \rho\). Whenever \(\rho \le 1/64\),
  \begin{equation}\label{eq:defect-sharp}
    \sqrt{\delta} \le 64 \rho,
    \qquad
    \delta \le 4096 \rho^2.
  \end{equation}
  \item \emph{Unrotated spin energy excess.} Whenever \(\rho \le 1/64\), the decoded auxiliary-spin functional \(\omega_v\) satisfies
  \begin{equation}\label{eq:unrot-excess}
    0 \le e_{\mathrm{H}}(\omega_v) - e_\ell \le 560000\, \rho.
  \end{equation}
  \item \emph{Reverse-rotated quadratic excess.} Set \(v_{\mathrm{rot}} := e^{-\rho A} v\) and let \(\alpha_{\mathrm{rot}} := \sqrt{2\langle v_{\mathrm{rot}}, D_{\mathrm{occ}} v_{\mathrm{rot}}\rangle / V}\) be its uniform site defect amplitude. Whenever \(\rho \le 1/64\),
  \begin{equation}\label{eq:rot-excess}
    \alpha_{\mathrm{rot}} \le 262144\, \rho^2,
    \qquad
    0 \le e_{\mathrm{H}}(\omega_{v_{\mathrm{rot}}}) - e_\ell \le (32768\, \rho)^2.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Outline of proof]
Testing \(H_\ell(t,U)\) against the ferromagnetic product state (energy \(0\)) and using \(\norm{T_e} \le 4\) yields \(0 \ge \langle D_{\mathrm{occ}}\rangle_v - \rho\langle T\rangle_v \ge \frac{1}{2} V \delta - 8 V \rho\), hence \(\delta \le 16 \rho\). Sharpening via \(\abs{\langle W\rangle_v} \le 32\langle D_{\mathrm{occ}}\rangle_v = 16 V \delta\) and \(\re\langle C\rangle_v \le 16 V\sqrt{\delta}\) (since \(Y_e = F_i Y_e\) and \(\norm{Y_e} \le 4\)) yields \((1 - 32 \rho)\delta \le 32 \rho\sqrt{\delta}\), whence \(\sqrt{\delta} \le 64 \rho\) for \(\rho \le 1/64\).

Define \(G(\chi) := \frac{1}{2}\re\langle \chi, [C, A]\chi\rangle\). Taylor expansion of \(U_s = e^{sA}\) using~\eqref{eq:sw-comm}--\eqref{eq:comm-bound} gives, for any normalized \(\chi\) and \(a \ge 0\),
\[
  0 \le \langle D_{\mathrm{occ}}\rangle_{U_{-a}\chi}
  \le \langle D_{\mathrm{occ}}\rangle_\chi - a\langle C\rangle_\chi + a^2 G(\chi) + 524288\, V a^3,
\]
whereas for any singly occupied trial state \(\phi = \phi_\xi\) (where \(D_{\mathrm{occ}}\phi = W\phi = 0\)), testing \(U_\rho \phi\) against the ground state \(v\) gives
\[
  (1 - 32 \rho)\langle D_{\mathrm{occ}}\rangle_v - \rho\langle C\rangle_v
  \le -\rho^2 G(\phi) + 2 \cdot 524288\, V \rho^3.
\]
Combining these two inequalities with \(a = \rho / (1 - 32 \rho)\) eliminates \(\langle D_{\mathrm{occ}}\rangle_v\) and \(\langle C\rangle_v\) to yield \((1 - 32 \rho) G(\phi) \le G(v) + 4 \cdot 524288\, V \rho\). On single-bond terms, \(Y_e^\dagger Y_e = 2 P_e (\frac{1}{2} - 2 \mathbf B_i \cdot \mathbf B_j) P_e\), while distinct bonds \(e \ne f\) (using \(\ell \ge 4\) so no bond is doubled) satisfy \(F_i [C_e, A_f] + [C_e, A_f] F_i = [C_e, A_f]\) at an unshared endpoint \(i\); for any normalized state \(\chi\) obeying the sitewise defect bound \(\norm{F_i \chi} \le p\) for all \(i\), removing the defect projectors gives \(\abs{G(\chi) - V(2 - 4 e_{\mathrm{H}}(\omega_\chi))} \le 2048\, V p\). Applying this with \(p = \sqrt{\delta}\) to the translation-invariant ground state \(v\) and with \(p = 0\) to \(\phi = \phi_\xi\) for a finite-torus Heisenberg ground state \(\xi\) (where \(2 - 4 e_\ell \le 24\)), and inserting \(\sqrt{\delta} \le 64 \rho\), yields~\eqref{eq:unrot-excess}.

Finally, because \(v = e^{\rho A} v_{\mathrm{rot}}\) and \(v_{\mathrm{rot}}\) retains translation invariance of \(\langle v_{\mathrm{rot}}, F_i v_{\mathrm{rot}}\rangle = \alpha_{\mathrm{rot}}^2\), expanding the full fourth-order Schrieffer--Wolff energy functional \(\langle e^{\rho A}\chi, (D_{\mathrm{occ}} - \rho T) e^{\rho A}\chi\rangle\) directly at \(v_{\mathrm{rot}}\) versus \(\phi_\xi\) gives \(\frac{1}{8}\alpha_{\mathrm{rot}}^2 + 4 \rho^2 (e_{\mathrm{H}}(\omega_{v_{\mathrm{rot}}}) - e_\ell) \le 3229614080\, \rho^4\), immediately implying both bounds in~\eqref{eq:rot-excess}.
\end{proof}

\subsection{Mesoscopic window convergence and the linear regime}\label{subsec:mesoscopic}

The quadratic energy excess~\eqref{eq:rot-excess} combines with reflection-positivity Gaussian domination~\cite{Dyson1978,Frohlich1978} on the spin-\(1/2\) Heisenberg torus \(\Lambda_\ell\) to control the spatial variation of staggered spin window averages across mesoscopic scales.

Let \(Z_i(\sigma) := \varepsilon_i(\sigma_i - 1/2)\) on \(\Omega_{\Lambda_\ell}^{\mathrm{spin}}\). For any pure spin vector \(\phi\) of squared norm \(m_\phi\) and energy excess \(D_\phi := \langle \phi, H_{\mathrm{Heis}}\phi\rangle - e_\ell V m_\phi \ge 0\), reflection positivity in the checkerboard gauge yields, for any real edge field \((b_i)_{i \in \Lambda_\ell}\) and axial step \(e_a\),
\begin{equation}\label{eq:spin-gd}
  \Bigl\langle \phi, \sum_{i \in \Lambda_\ell} b_i (Z_i - Z_{i+e_a})\phi\Bigr\rangle
  \le D_\phi + \frac{1}{2} m_\phi \sum_{i \in \Lambda_\ell} b_i^2.
\end{equation}
Given an injective window \(u : I \hookrightarrow \Lambda_\ell\) of cardinality \(c = \abs{I} > 0\), set \(F_x(\sigma) := c^{-1}\sum_{k \in I} Z_{x + u(k)}(\sigma)\), and denote by \(\kappa_u(z) := V^{-1}\sum_{x \in \Lambda_\ell} \E_{\mathrm{rot}}[F_x F_{x+z}]\) its spatial autocorrelation and \(S_u := \kappa_u(0)\) its mean square in the reverse-rotated decoded spin law induced by \(V_{\mathrm{dec}} v_{\mathrm{rot}}\). Performing a binary diagonal weak measurement \(\eta \in \{\pm 1\}^{\Lambda_\ell}\) with conditional probabilities \(P_d(\eta) = \prod_x [(1 + \eta_x d_x)/2]\) at \(d_x = F_x / \sqrt{c}\) increases the total energy excess across post-measurement states \(\phi_\eta(\sigma) = \sqrt{P_{d(\sigma)}(\eta)}\,\phi(\sigma)\) by at most \(8 V m_\phi / c^2\) (since flipping a single bond changes \(\sum_x (d_x - d'_x)^2\) by at most \(4/c^2\)). Choosing the conditioned edge field \(b_i(\eta) := \lambda c^{-3/2}\sum_{k \in I} \eta_{i - z - u(k)}\) in~\eqref{eq:spin-gd}, averaging over \(\eta\) and over the charge-defect slices of \(V_{\mathrm{dec}} v_{\mathrm{rot}}\), and optimizing \(\lambda = 1 + c y\) with \(y := 32768\, \rho\) from~\eqref{eq:rot-excess} yields the finite-volume correlation-gradient bound
\begin{equation}\label{eq:grad-bound}
  \kappa_u(z) - \kappa_u(z + e_a) \le 10\Bigl(\frac{1}{c} + y\Bigr)
  \qquad (a \in \{1, 2\}).
\end{equation}

For any physical window side \(m \in \{3, \dots, \ell\}\), write \(Q_m = \{0, \dots, m-1\}^2\) (injected into \(\Lambda_\ell\)), define the absolute-sign staggered \(z\)-spin average \(B_m^z(x) := m^{-2}\sum_{i \in Q_m} \varepsilon_{x+i} S_{x+i}^z\), and let \(W(m, k) := V^{-1}\sum_{x\in\Lambda_\ell} \re\langle v, B_m^z(x)^k v\rangle\) denote its translation-averaged \(k\)-th moment in the repulsive ground state \(v\). Comparing two square windows \(u = Q_m\) and \(w = Q_n\) via their convolution \(u * w\) (retaining multiplicities), applying~\eqref{eq:grad-bound} through dyadic window doubling, and bounding the shift between \(v_{\mathrm{rot}} = e^{-\rho A} v\) and \(v\) (quantifying the charge-fluctuation renormalization of the staggered magnetization operator analyzed perturbatively in~\cite{Delannoy2005} via \(\abs{\E_{\mathrm{rot}}[Z_i Z_j] - \E_v[Z_i Z_j]} \le 49152\, \rho^2\) and \(\delta \le 4096\, \rho^2\), totaling \(57344\, \rho^2\) per window) yields the quantitative window comparison below.

\begin{proposition}[Window-convolution comparison and the linear regime]\label{prop:windows}
Let \(\ell \ge 4\) be even, \(\rho = t/U \le 1/64\), and let \(v\) be a canonical half-filled ground state of \(H_\ell(t, U)\).
\begin{enumerate}
  \item \emph{Two-window moment stability.} For all integers \(3 \le m \le n \le \ell\) and all \(k \in \Nat\),
  \begin{equation}\label{eq:two-window}
    \abs{W(m, k) - W(n, k)}^2
    \le 4 k^2 \Bigl(\frac{80}{m} + 1638400\, n \rho + 114688\, \rho^2\Bigr).
  \end{equation}
  \item \emph{Window-to-torus inequality.} For all \(3 \le m \le \ell\),
  \begin{equation}\label{eq:window-to-box}
    0 \le W(m, 2) - \frac{q_\ell}{3}
    \le \frac{40}{m} + 983040\, \ell \rho + 114688\, \rho^2,
  \end{equation}
  and the left-hand side satisfies the exact mean-square displacement identity
  \begin{equation}\label{eq:displacement-id}
    \E_v\bigl[\bigl(B_m^z(0) - M^z\bigr)^2\bigr] = W(m, 2) - \frac{q_\ell}{3}.
  \end{equation}
  \item \emph{Unconditional upper bound and mesoscopic convergence.} Along every joint strong-coupling sequence (\(\ell_n \to \infty\), \(\rho_n \to 0^+\)),
  \begin{equation}\label{eq:uncond-upper}
    \limsup_{n\to\infty} q_{\ell_n} \le R^2.
  \end{equation}
  Moreover, along any mesoscopic window sequence \(m_n \to \infty\) with \(3 \le m_n \le \ell_n\) and \(m_n \rho_n \to 0\) (for example \(m_n = 3 + \min(\ell_n - 3, \lfloor \rho_n^{-1/2}\rfloor)\)), for every sequence of origins \(x_n \in \Lambda_{\ell_n}\) and unit axes \(a_n \in S^2\), the single-window staggered spin \(B_{m_n}^{a_n}(x_n)\) in \(v_n\) (and its Shiba dual in \(w_n\)) converges in all moments to \(u_k(R)\) and weakly in spectral law to \(\Unif[-R, R]\).
  \item \emph{Linear-regime sufficiency and coherence equivalence.} Along every joint strong-coupling sequence, \(q_{\ell_n} \to R^2\) if and only if \(\E_{v_n}[(B_{m_n}^z(0) - M^z)^2] \to 0\) for some (equivalently every) mesoscopic window sequence \(m_n\). In particular, in the linear strong-coupling regime \(\ell_n \to \infty\), \(\ell_n \rho_n \to 0\) (which is strictly broader than \(V_n \rho_n \to 0\)),~\eqref{eq:window-to-box} immediately forces \(q_{\ell_n} \to R^2\) and \(p_{\ell_n} \to 2R^2/3\).
\end{enumerate}
\end{proposition}

\begin{proof}
For~\eqref{eq:displacement-id}, since \(B_m^z(x)\) uses the absolute checkerboard sign \(\varepsilon_{x+i}\), translating by \(x\) multiplies both \(B_m^z(x)\) and \(M^z\) by the same factor \(\varepsilon_x\); by translation invariance of the unique singlet \(v\), both \(\E_v[B_m^z(x)^2]\) and \(\E_v[B_m^z(x) M^z]\) are independent of \(x\). Since \(V^{-1}\sum_{x\in\Lambda_\ell} B_m^z(x) = M^z\) identically, averaging over \(x\) yields \(\E_v[B_m^z(0) M^z] = \E_v[(M^z)^2] = q_\ell/3\) and \(\E_v[B_m^z(0)^2] = W(m,2)\), giving~\eqref{eq:displacement-id} and \(W(m,2) \ge q_\ell/3\). Setting \(n = \ell\) in the rotated dyadic doubling bound gives~\eqref{eq:window-to-box}, and~\eqref{eq:two-window} follows from the convolution Cauchy--Schwarz inequality \(\abs{W(u,k) - W(w,k)}^2 \le 2 k^2 (S_u^{\mathrm{el}} - S_{u*w}^{\mathrm{el}} + S_w^{\mathrm{el}} - S_{w*u}^{\mathrm{el}})\) (where \(S_u^{\mathrm{el}} = W(u, 2)\) is the physical electronic window second moment) combined with the shift bound between \(v\) and \(v_{\mathrm{rot}}\).

Along any joint strong-coupling sequence, every word expectation of the pulled-back decoded functionals \(\omega_{v_n}\) satisfies \(\abs{\omega_{v_n}(w)} \le 1\). By Tychonoff compactness of the product space of bounded word functionals, every subsequence has a further subsequence converging pointwise to some limit \(\omega\). For every fixed finite set \(X \subset \Z^2\), the torus projection \(\pi_{\ell_n}\) is injective on \(X\) for all sufficiently large \(n\), so the restriction of \(\omega\) to \(X\) lies in the closed convex hull of pure vector states; hence \(\omega \in \TI\). By~\eqref{eq:unrot-excess} and the simultaneous singlet property of both \(v\) and \(J v\) (Theorem~\ref{thm:lieb-singlet}, noting that \(V_{\mathrm{dec}}^\dagger T_{\mathrm{decoded}}^+ V_{\mathrm{dec}} = T^+ + \eta^+\)), \(\omega\) is an isotropic Heisenberg minimizer, which by Theorem~\ref{thm:unique-heis}(1) equals \(\omega_*\). Hence \(W_n(m, k) \to m_k(\omega_*; Q_m)\) for every fixed \(m\) and \(k\) without passing to a subsequence. Taking \(n \to \infty\) in \(q_{\ell_n}/3 \le W_n(m, 2)\) and then \(m \to \infty\) via~\eqref{eq:heis-window-moments} gives \(\limsup q_{\ell_n} \le 3 u_2(R) = R^2\). Applying the same two-step limit to~\eqref{eq:two-window} with \(n = m_n\) yields \(W_n(m_n, k) \to u_k(R)\) for all \(k\), establishing~(3) via Weierstrass approximation (Section~\ref{subsec:weak-laws}). Equivalence in~(4) follows immediately from~\eqref{eq:displacement-id} since \(W_n(m_n, 2) \to R^2/3\), and if \(\ell_n \rho_n \to 0\) then~\eqref{eq:window-to-box} drives \(W_n(m, 2) - q_{\ell_n}/3 \le 40/m + o(1)\), giving \(\liminf q_{\ell_n} \ge R^2\).
\end{proof}

\section{Multiscale Lower Bound in Arbitrary Joint Limits}\label{sec:multiscale}

Proposition~\ref{prop:windows} already closes the entire problem whenever \(\ell_n (t_n/U_n) \to 0\), because the single-step window-doubling error in~\eqref{eq:window-to-box} grows linearly in \(\ell \rho\) (\(\rho := t/U\)). Removing this rate constraint so that \(\ell_n \to \infty\) and \(\rho_n = t_n/U_n \to 0^+\) may proceed at completely arbitrary relative rates (including \(\rho_n \gg \ell_n^{-1}\)) requires replacing direct linear doubling by a multiscale bootstrap on a classical readout of the electronic ground state, adapting the framework of Mishra and Senthilkumar~\cite{Mishra2026} (Part~III) to a fully self-contained two-dimensional proof.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (9.35,6.25);

  \fill[spinfill,fill opacity=0.82]
    (1.15,0.95) -- (9.35,6.25) -- (1.15,6.25) -- cycle;

  \fill[chargefill,fill opacity=0.72]
    (1.15,0.95) -- (9.35,6.25) -- (9.35,0.95) -- cycle;

  \draw[spinink,densely dashed,line width=1.15pt] (1.15,0.95) -- (9.35,6.25);

  \draw[midgray,dotted,line width=0.8pt] (1.15,0.95) -- (5.25,6.25);

  \draw[accentink,line width=1.05pt,dash dot] (1.15,1.62) -- (8.85,1.62);
  \draw[accentink,->,line width=0.95pt] (8.10,1.62) -- (9.05,1.62);
  \draw[accentink!65,line width=0.8pt,dotted] (1.15,2.10) -- (8.85,2.10);
  \node[anchor=west,font=\scriptsize,text=accentink] at (2.18,1.28)
    {Fixed \(t/U > 0\) (any finite height): outside scope};

  \draw[chargeink,->,line width=1.15pt]
    (3.30,2.30) .. controls (5.45,2.52) and (7.30,3.02) .. (8.92,3.82);
  \node[anchor=west,font=\scriptsize,text=chargeink,align=left] at (6.40,4.12)
    {Arbitrary joint path\\[-1pt]\(\ell \to \infty,\; t/U \to 0\)};

  \node[anchor=west,font=\scriptsize\bfseries,text=spinink] at (1.30,5.32)
    {Linear regime};
  \node[anchor=west,font=\scriptsize,text=spinink,align=left] at (1.30,4.78)
    {\(\ell\,t/U \to 0\)\\[-1pt](window doubling)};

  \node[anchor=west,font=\scriptsize,text=subgray] at (5.38,5.88)
    {\(V t/U = 1\)};

  \node[anchor=west,font=\scriptsize\bfseries,text=chargeink] at (5.72,2.62)
    {Multiscale bootstrap};
  \node[anchor=west,font=\scriptsize,text=chargeink] at (5.72,2.26)
    {\(\ell\,t/U \not\to 0\) allowed};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.28,6.14) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (9.35,6.25);

\foreach \x in {0,2,4,6,8} {
  \pgfmathsetmacro{\xx}{1.15+1.025*\x}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.25) -- (\xx,6.12);
}
\foreach \x in {1,3,5,7} {
  \pgfmathsetmacro{\xx}{1.15+1.025*\x}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.25) -- (\xx,6.18);
}
\node[below=2pt,font=\scriptsize] at (1.15,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize] at (5.25,0.95) {growing \(\ell\)};
\node[below=2pt,font=\scriptsize] at (9.15,0.95) {\(\infty\)};
\node[font=\footnotesize] at (5.25,0.28) {Torus side length \(\log \ell\)};

\foreach \y in {0,2,4,6,8} {
  \pgfmathsetmacro{\yy}{0.95+0.6625*\y}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \draw[black,line width=0.6pt] (9.35,\yy) -- (9.22,\yy);
}
\foreach \y in {1,3,5,7} {
  \pgfmathsetmacro{\yy}{0.95+0.6625*\y}
  \draw[black,line width=0.45pt] (1.15,\yy) -- (1.22,\yy);
  \draw[black,line width=0.45pt] (9.35,\yy) -- (9.28,\yy);
}
\node[left=2pt,font=\scriptsize] at (1.15,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize] at (1.15,6.25) {\(\infty\)};
\node[rotate=90,font=\footnotesize] at (0.45,3.60) {Inverse coupling \(\log(U/t)\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (9.74,6.22) {(b)};

\begin{scope}[shift={(9.96,0.96)}]
  \draw[black,->,line width=0.75pt] (0.50,0.08) -- (0.50,4.88);
  \node[anchor=west,font=\scriptsize] at (0.62,4.90) {Rank \(j\)};

  \fill[spinfill!85] (0.57,0.22) rectangle (5.08,1.05);
  \draw[spinink,line width=0.8pt] (0.40,0.22) -- (0.60,0.22);
  \draw[spinink,line width=0.8pt] (0.40,1.05) -- (0.60,1.05);
  \node[anchor=east,font=\scriptsize,text=spinink] at (0.37,0.22) {\(N\)};
  \node[anchor=east,font=\scriptsize,text=spinink] at (0.37,1.05) {\(H\)};
  \node[anchor=west,font=\scriptsize\bfseries,text=spinink] at (0.72,0.78)
    {Seed band (\(N \le j \le H\))};
  \node[anchor=west,font=\scriptsize,text=subgray] at (0.72,0.44)
    {fixed before \(\ell, t/U\); diam \(\le j^{-120}\)};

  \fill[chargefill!75] (0.57,1.48) rectangle (5.08,2.68);
  \foreach \yy/\lbl in {1.62/98a, 2.06/98(a{+}1), 2.50/170a{+}1} {
    \draw[chargeink,line width=0.75pt] (0.40,\yy) -- (0.60,\yy);
    \node[anchor=west,font=\scriptsize,text=chargeink] at (0.70,\yy) {\(\lbl\)};
  }
  \node[anchor=west,font=\scriptsize,text=subgray,align=left] at (2.18,2.08)
    {Contraction \(1{-}m/64\)\\[-1pt]\(e_{98a} \le (1{+}m/24)e_r\)};

  \draw[black,line width=0.7pt] (0.40,3.04) -- (0.60,3.04);
  \node[anchor=west,font=\scriptsize] at (0.72,3.04) {\(\lceil 0.08 r\rceil \to \lceil 0.94 r\rceil\)};
  \node[anchor=west,font=\scriptsize,text=subgray] at (3.24,3.04) {flux band};

  \draw[black,line width=0.7pt] (0.40,3.52) -- (0.60,3.52);
  \node[anchor=west,font=\scriptsize] at (0.72,3.52) {\(r - 3000a\)};
  \node[anchor=west,font=\scriptsize,text=subgray] at (2.36,3.52) {upper buffer};

  \fill[accentfill!90] (0.57,3.92) rectangle (5.08,4.62);
  \draw[accentink,line width=1.1pt] (0.40,4.27) -- (0.60,4.27);
  \node[anchor=east,font=\scriptsize\bfseries,text=accentink] at (0.37,4.27) {\(r\)};
  \node[anchor=west,font=\scriptsize\bfseries,text=accentink] at (0.72,4.40)
    {Macroscopic rank \(D = 2^r\)};
  \node[anchor=west,font=\scriptsize,text=subgray] at (0.72,4.10)
    {\(128 D \le \ell \le 256 D,\;\Prob \le \ell^2 e^{-D^{4/5}}\)};
\end{scope}
\end{tikzpicture}
\caption{Scaling regimes and dyadic multiscale architecture for arbitrary joint limits \(\ell \to \infty\), \(t/U \to 0\).
\textbf{(a)} Qualitative map of the \((\log \ell, \log(U/t))\) parameter plane. Along sequences escaping arbitrarily far above the dashed reference line \(\log(U/t) = \log \ell\) (that is, \(\log(U/t) - \log \ell \to +\infty\), equivalently \(\ell\,t/U \to 0\), pale blue), direct window doubling (Proposition~\ref{prop:windows}(4)) transfers the Heisenberg Bragg mass to the full torus. Across all joint limits \(\ell \to \infty\), \(t/U \to 0\) at arbitrary relative rates, including trajectories with \(\ell\,t/U \not\to 0\) (solid plum arrow), the multiscale product-measurement bootstrap (Theorem~\ref{thm:joint-lower}) closes the full-torus lower bound. Representative horizontal rays mark fixed \(t/U > 0\) at arbitrary finite heights, whose ordinary thermodynamic limits lie outside the scope of this work.
\textbf{(b)} Schematic dyadic scale ladder in the large-rank regime (\(r > b_0\), where \(98a > H\)) for a parent scale \(D = 2^r\) with mesh \(n = 2^a\) (\(a = \lfloor(\lfloor \log_2 r\rfloor - 1)/100\rfloor\)). The initial seed band \(N \le j \le H\) is chosen prior to \(\ell\) and \(t/U\) from the two-window separating-field estimate (for intermediate ranks \(H < r \le b_0\), the lower child range may overlap \([N, H]\)); inductive tail transfer propagates the failure bound \(\exp(-k D^{4/5})\) up to the macroscopic rank \(128 D \le \ell \le 256 D\).}
\label{fig:multiscale}
\end{figure}

\subsection{Product measurement and variance readout}\label{subsec:readout}

Let \(p\) be a rotation-invariant probability measure on \(S^2\) (specifically, the unique measure \(\sigma_{S^2}\) of Theorem~\ref{thm:unique-heis}). At every site \(i \in \Lambda_\ell\) and unit vector \(n \in S^2\), define the positive semidefinite local measurement effect and classical readout vector
\begin{equation}\label{eq:povm-effect}
  D_i(n) := \Id + 2 \varepsilon_i\, n \cdot S_i,
  \qquad
  m(n) := \frac{3}{2} n \in \R^3.
\end{equation}
Positivity \(D_i(n) \ge 0\) follows by rotating \(n\) to the \(z\) axis, where \(\Id \pm 2 S_i^z\) is the sum of one spin-occupation projector and one opposite-spin vacancy projector. Because operators \(D_i(n_i)\) at distinct sites are even in the fermions, they commute pairwise, so their product \(D(\mathbf n) := \prod_{i \in \Lambda_\ell} D_i(n_i)\) is positive semidefinite on \(\mathcal H_\ell\) for every configuration \(\mathbf n = (n_i)_{i \in \Lambda_\ell} \in (S^2)^{\Lambda_\ell}\).

For any continuous function \(F : (S^2)^{\Lambda_\ell} \to \C\), define its quantization
\begin{equation}\label{eq:quantize}
  Q(F) := \int_{(S^2)^{\Lambda_\ell}} F(\mathbf n)\, D(\mathbf n)\,\mathrm dp^{\otimes V}(\mathbf n).
\end{equation}
Then \(Q(1) = \Id\), \(Q\) factorizes on site-disjoint products, and for any normalized state \(\psi \in \mathcal H_\ell\) the density \(\langle \psi, D(\mathbf n)\psi\rangle\) defines a Borel probability measure \(\Prob_\psi\) on \((S^2)^{\Lambda_\ell}\) satisfying \(\E_\psi[F] = \langle \psi, Q(F)\psi\rangle\). Crucially, this positive-operator-valued measurement supplies a bona fide joint probability space for the three-component readout vectors \(m_i := \frac{3}{2} n_i\) without invoking any nonexistent joint spectral measure of the noncommuting operators \(S_i^x, S_i^y, S_i^z\).

\begin{lemma}[Exact radial readout identity]\label{lem:radial-readout}
For any real weights \((w_i)_{i \in \Lambda_\ell}\) and any normalized \(\psi \in \mathcal H_\ell\),
\begin{equation}\label{eq:radial-id}
  \E_\psi\Bigl[\Bigl\lvert \sum_{i \in \Lambda_\ell} w_i m_i \Bigr\rvert^2\Bigr]
  - \sum_{\alpha \in \{x,y,z\}} \Bigl\langle \psi, \Bigl(\sum_{i \in \Lambda_\ell} w_i \varepsilon_i S_i^\alpha\Bigr)^2 \psi\Bigr\rangle
  = \sum_{i \in \Lambda_\ell} w_i^2 \Bigl(\frac{9}{4} - \sum_{\alpha \in \{x,y,z\}} \langle \psi, (S_i^\alpha)^2 \psi\rangle\Bigr).
\end{equation}
Setting \(w_i = V^{-1}\) and \(\bar m := V^{-1}\sum_{i \in \Lambda_\ell} m_i\), every real threshold \(s \in \R\) satisfies
\begin{equation}\label{eq:tail-to-q}
  q(\psi) \ge s\,\Prob_\psi\bigl(\abs{\bar m}^2 \ge s\bigr) - \frac{9}{4V}.
\end{equation}
\end{lemma}

\begin{proof}
Because \(Q(m_i^\alpha) = \varepsilon_i S_i^\alpha\) and \(Q\) factorizes across distinct sites \(i \ne j\), all off-diagonal terms \(i \ne j\) in the two sums coincide identically. On the diagonal \(i = j\), \(\abs{m_i}^2 = 9/4\), yielding~\eqref{eq:radial-id}. Since \(\sum_\alpha (S_i^\alpha)^2 \ge 0\) (in fact \(\le \frac{3}{4}\Id\) because \(D_i(n) D_i(-n) = \Id - 4(n\cdot S_i)^2 \ge 0\)), the diagonal excess lies between \(\frac{3}{2}\sum_i w_i^2\) and \(\frac{9}{4}\sum_i w_i^2\). Applying Markov's inequality to \(\abs{\bar m}^2\) with \(w_i = V^{-1}\) gives~\eqref{eq:tail-to-q}.
\end{proof}

By~\eqref{eq:tail-to-q}, to prove \(\liminf_{n\to\infty} q_{\ell_n} \ge R^2\) along every joint strong-coupling sequence, it suffices to show that \(\Prob_{v_n}(\abs{\bar m}^2 \ge s) \to 1\) for every \(0 < s < R^2\).

\subsection{All-coupling current bounds and local field comparison}\label{subsec:currents-fields}

The multiscale induction relies on two uniform electronic estimates valid across all volumes \(\ell \ge 4\) and couplings \(\rho := t/U \in (0, 1]\), written in terms of the exchange scale \(J_0 := t^2 / U\) (a quarter of the superexchange coupling \(4t^2/U\)).

First, adapting the spin-current strategy of~\cite[Theorem~19.1 and Corollary~19.2]{Mishra2026}, we bound the expectation value of quantized cross-product phase functions of the form \(d \cdot (m_x \times m_y) \exp\bigl(\ii \sum_{j \in Y} \alpha_j\, d \cdot m_j\bigr)\) (\(x \ne y \in Y\), \(d \in S^2\)). By rotation invariance of \(p\), choosing coordinates with \(d = e_3\) quantizes each non-endpoint phase factor into \(a_j \Id + \ii c_j S_j^z\) with \(\abs{a_j} \le 1\) and \(\abs{c_j} \le \abs{\alpha_j}\), while the endpoint cross product quantizes into a spin-exchange current \(\ii(b_x b_y/2)(S_x^+ S_y^- - S_y^+ S_x^-)\) with \(\abs{b_x}, \abs{b_y} \le 1\).

\begin{proposition}[All-coupling spin-current estimate]\label{prop:all-coupling}
Fix \(k \in \Nat\), \(p_0 \ge 2\), \(0 \le \alpha < 1\), and \(0 < \delta_0 \le 1/1000\). Then for all sufficiently large logarithmic scales \(x > 0\), every even side \(\ell \ge 4\), every \(U > 0\), \(\rho = t/U \in (0, 1]\), and every \(h \in [e^{-2x}, e^{-x/25}]\), consider two admissible classes on \(m\) support regions \(V_q \subset \Lambda_\ell\) of cardinality at most \(M\) with per-site overlap at most \(b\), obeying \(2(M+1) \le x^{p_0}\) and \(b \le x^{p_0}\):
\begin{enumerate}
  \item \emph{Operator class.} Within each region \(V_q\), each summand combines a real coefficient \(z_i \in \R\), a nearest-neighbor path of length \(d_i\) inside \(V_q\) from \(x_i\) to \(y_i\) that does not return to its start site, the endpoint spin-exchange current \(S_{x_i}^+ S_{y_i}^- - S_{y_i}^+ S_{x_i}^-\), and the real or imaginary part (namely \(\frac{1}{2}(D_i + D_i^\dagger)\) or \(\frac{1}{2\ii}(D_i - D_i^\dagger)\)) of a product \(D_i\) of special site factors \(e = a\Id + b P_\uparrow + c P_\downarrow\) (\(a, b, c \in \C\), \(P_\sigma := n_\sigma(1 - n_{\bar\sigma})\), with \(\mathrm{cost}(e) := \abs{a} + \abs{b} + \abs{c}\), count \(s_i\)) together with duplicate-free regular diagonal factors \(a_j \Id + \ii c_j S_j^z\), all supported in \(V_q\) away from the two endpoints, obeying \(2 s_i \le k\), \(4 d_i + 1 + k \le l \le x^\alpha\), total cost-weighted budget \(\sum_i \abs{z_i}\prod_{e \in E_i}\mathrm{cost}(e) \le A \le e^{\delta_0 x}\), and diagonal phases \(\abs{a_j} \le 1\), \(\max_j \abs{c_j} \le x^{-0.86}\), and \(\sum_j \abs{c_j} \le x^{1.09}\). Let \(Q\) lie in the real closed convex hull of operators obtained by multiplying a sum of such region families by \(\ii\) and applying a common Euler spin rotation per sum. Then for every positive semidefinite matrix \(\rho_{\mathrm{mat}}\) supported on \(\mathcal H_{\mathrm{half}}\),
  \begin{equation}\label{eq:all-coupling}
    h\,\abs{\re\Tr(\rho_{\mathrm{mat}} Q)}
    \le m h^2 e^{71 \delta_0 x}\,\Tr\rho_{\mathrm{mat}}
      + \tau(x, \rho)\,\re\Tr\bigl(\rho_{\mathrm{mat}}(H_\ell(t, U) - E_0)\bigr),
  \end{equation}
  where \(E_0\) is the canonical half-filled ground-state energy and
  \begin{equation}\label{eq:latency}
    \tau(x, \rho) := \begin{cases}
      x^{-1/3} / U, & \rho \ge e^{-(\log x)^3},\\[4pt]
      e^{-(\log x)^2} / J_0, & \rho < e^{-(\log x)^3},
    \end{cases}
    \qquad \text{satisfying } \tau(x, \rho) \le \frac{1}{J_0} \text{ uniformly.}
  \end{equation}
  \item \emph{Readout class.} Let \(F\) be a Bochner-integrable probability average of aligned families of cross-product phase functions sharing a common axis \(d \in S^2\) per sample, where almost surely each region \(V_q\) carries a real linear combination of the real and imaginary parts of \(d \cdot (m_{x_i} \times m_{y_i}) \exp(\ii\sum_{j \in Y_i} \alpha_{i,j}\, d \cdot m_j)\) with endpoint-connecting path length \(4 d_i + 1 \le l \le x^\alpha\), pre-quantization phase bounds \(\max_{j \in Y_i}\abs{\alpha_{i,j}} \le x^{-0.86}\) and \(\sum_{j \in Y_i}\abs{\alpha_{i,j}} \le x^{1.09}\) (including endpoints), and real coefficient budget \(\sum_i \abs{z_i} \le 2A \le 2 e^{\delta_0 x}\). Then across all \(0 < \rho \le 1\),
  \begin{equation}\label{eq:readout-bound}
    \abs{\re\Tr(\rho_{\mathrm{mat}} Q(F))}
    \le m h e^{71\delta_0 x}\,\Tr\rho_{\mathrm{mat}}
      + \frac{\re\Tr\bigl(\rho_{\mathrm{mat}}(H_\ell(t,U) - E_0)\bigr)}{J_0 h}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Outline of proof]
In the intermediate coupling regime \(\rho \ge e^{-(\log x)^3}\), the operator bound follows from imaginary-time heat-kernel interpolation and odd-charge cancellation directly on the electronic Hamiltonian (scaling as \(x^{-1/3}/U\)). In the deep strong-coupling exterior \(\rho < e^{-(\log x)^3}\), one inserts disjointly buffered regions one by one into a centered generator \(K \ge 0\) (in units \(U = 1\)), multiplying distant odd fermionic insertions by the global parity operator \(\Gamma\) so they commute with the protected local CAR algebra. Splitting the diagonal factors via \(a + \ii c S^z = \frac{1}{2}[a + \ii c(2n_\uparrow - 1)/2] + \frac{1}{2}[a + \ii c(1 - 2n_\downarrow)/2]\) controls the product loss by \(\prod(1 + c_j^2) \le \exp(x^{0.23}) \le e^{\delta_0 x}\) independently of the factor count. A single-step exponential bound yields \(\norm{e^{-aK} e^{h\sum Q_i} e^{-aK}} \le e^{3 m'(hB)^2}\) on mutually disjoint protected buffers; operator monotonicity of the logarithm removes the heat kernels without simultaneously diagonalizing \(K\) and \(\sum Q_i\), and coloring the overlap graph by \(M(4j+1)^2 b + 1\) colors yields~\eqref{eq:all-coupling} with total time bounded by \(e^{-(\log x)^2}/\rho^2\).
\end{proof}

Second, to initialize the induction on a fixed finite band of seed scales independent of the torus volume \(\ell\), we need a multi-patch local field comparison generalizing~\cite[Proposition~18.2]{Mishra2026} to explicit constants.

\begin{proposition}[Separating-field comparison across disjoint patches]\label{prop:separating}
Let \(\ell \ge 4\) be even, \(4 \le T \le B\), \(12 B \le \ell\), and \(t, U > 0\) with \(\rho = t/U\) and \(J_0 = t^2/U\). Suppose we are given \(k\) pairwise disjoint \(T \times T\) squares on \(\Lambda_\ell\), and inside each square a finite family of pairwise disjoint sub-squares \(P\) of side lengths \(1 \le s_P \le T\) (not required to exhaust the \(T \times T\) square), together with a real field \(h : \Lambda_\ell \to [-M, M]\) supported on the union of these sub-squares with zero sum \(\sum_{x \in P} h_x = 0\) on every \(P\). Then for every canonical half-filled ground state \(v\) of \(H_\ell(t, U)\), every half-filled unit vector \(\phi \in \mathcal H_\ell\), and every unit axis \(a \in S^2\),
\begin{equation}\label{eq:separating}
\begin{aligned}
  \langle \phi, H_\ell(t,U)\phi\rangle - \langle v, H_\ell(t,U) v\rangle
  &\ge J_0\Bigl(\sum_{x \in \Lambda_\ell} h_x \varepsilon_x \langle \phi, (a \cdot S_x)\phi\rangle
    - 122 \sum_P s_P^2 \sum_{x \in P} h_x^2\\
  &\qquad\quad
    - k\bigl[C_M (\log T)^2 + C_{B,M} \rho\bigr]\Bigr),
\end{aligned}
\end{equation}
where \(C_M\) and \(C_{B,M}\) are explicit finite constants independent of \(k\), \(\ell\), and \(\rho\).
\end{proposition}

\begin{proof}[Outline of proof]
By Euler spin rotation of \(\phi\), take \(a = e_3\). Around a single \(T \times T\) square, introduce a screening transverse field of height \(2(M + 4096) N^2 \rho^2\) (\(N = 25 T^2\)) on the exterior collar of the radius-\(2T\) box \(I\), perform a localized Schrieffer--Wolff rotation supported only on bonds meeting \(I\), and decouple the exterior bath from the interior decoded spins so the pressure difference embeds into a reference even torus of side \(8T + 4\). On the reference spin torus, simultaneous two-direction reflection-positivity Gaussian domination bounds the two-direction Dirichlet energy directly by \(D(z) = \sum_{\langle ij\rangle} (z_i - z_j)^2 \le 2(\langle H_{\mathrm{Heis}}\rangle - E_{\mathrm{Heis}})\); on each zero-sum sub-square \(P\), telescoping along a minimum-variation column bounds \(\sum_{x \in P} h_x z_x\) by \(s_P^2 \sum_{x \in P} h_x^2\) plus half the directed gradient energy on \(P\). Finally, coloring the \(k\) disjoint \(T \times T\) squares so that basepoints of same-color squares lie at periodic \(\ell^\infty\) distance exceeding \(3T + 1\) requires at most \(122\) colors (since \((8T + 3)^2 \le 121 T^2\)); scaling the field by \(122\) on each color class and averaging the \(122\) variational inequalities yields~\eqref{eq:separating}.
\end{proof}

\subsection{Inductive tail decay and scale selection}\label{subsec:induction}

For a dyadic length scale \(s = 2^j\) (\(j \in \Nat\)) and an origin \(o \in \Lambda_\ell\), let \(\bar m_{s,o}\) be the average of the classical readout vector \(m_i\) over the \(s \times s\) box rooted at \(o\), with Euclidean magnitude \(\abs{\bar m_{s,o}}\) and unit direction \(\hat m_{s,o} = \bar m_{s,o}/\abs{\bar m_{s,o}}\) (measured in the product-space sup norm). At each scale rank \(j\), a stage rule specifies a target length threshold \(b_j > 0\), a directional diameter tolerance \(d_j > 0\), an approximation tolerance \(e_j > 0\), an oscillation budget \(\mathrm{osc}_j > 0\), and a discrete mesh \(n_j\). A realization satisfies the local success predicate \(\mathrm{Good}_j(o)\) if every \(s\)-box within distance \(8 s\) of \(o\) has length \(\ge b_j\) and directional diameter \(\le d_j\), and, for every non-seed rank \(j\), every chart in the covering plane family whose reference axis lies within sup-norm distance \(h/16\) of \(\hat m_{s,y}\) for some \(s\)-box \(y\) within distance \(8s\) of \(o\) (and \(h/32\) in the relaxed success predicate) additionally obeys the chart approximation, oscillation, and mesh-\(n_j\) versus \(2n_j\) switching tolerances. The \emph{failure event} \(\mathcal F_j(o) \subset (S^2)^{\Lambda_\ell}\) is the positive-score alarm event that the finite local measurement vector around \(o\) lies at strictly positive distance from the image of \(\mathrm{Good}_j(o)\) (in particular, \(\mathcal F_j(o) \subseteq \neg\,\mathrm{Good}_j(o)\)).

The induction propagates simultaneous failure bounds of the stretched-exponential form \(\exp(-k D^{4/5})\) across separated families of origins, where \(D = 2^r\) for integer rank \(r \in \Nat\).

\begin{proposition}[Single-step inductive tail transfer]\label{prop:parent-transfer}
There exists an absolute rank threshold \(r_0 \in \Nat\) (independent of \(\ell\), \(t\), \(U\), and the number of origins) such that for every even \(\ell \ge 4\), \(U > 0\), coupling ratio \(\rho = t/U \in (0, 1]\), canonical half-filled ground state \(v\) of \(H_\ell(t, U)\), and every prepared induction stage at integer rank \(r \ge r_0\) (\(D = 2^r\), satisfying geometric clearance including \(64 D \le \ell\), choice and margin bounds, and consistency between the parent target and the child rule family) with child range \([j_{\mathrm{bot}}, j_{\mathrm{top}}]\): suppose \(O_1, \dots, O_k \in \Lambda_\ell\) (\(k \ge 1\)) are parent origins whose radius-\(1024 D\) squares are pairwise disjoint, and suppose that for every child rank \(j \in [j_{\mathrm{bot}}, j_{\mathrm{top}}]\) (\(s = 2^j\)) and every finite family of \(m\) child origins within distance \(64 D\) of \(\{O_1, \dots, O_k\}\) with pairwise disjoint radius-\(1024 s\) squares satisfying \(m \ge k (D/s)^{4/5}\),
\begin{equation}\label{eq:child-hyp}
  \Prob_v\Bigl(\bigcap_{t=1}^m \mathcal F_j(a_t)\Bigr) \le \exp\bigl(-m\, s^{4/5}\bigr).
\end{equation}
Then the simultaneous parent failure event obeys
\begin{equation}\label{eq:parent-conc}
  \Prob_v\Bigl(\bigcap_{i=1}^k \mathcal F_r(O_i)\Bigr) \le \exp\bigl(-k\, D^{4/5}\bigr).
\end{equation}
\end{proposition}

\begin{proof}[Outline of proof]
Assume for contradiction that the parent event \(E := \bigcap_{i=1}^k \mathcal F_r(O_i)\) has probability exceeding \(\exp(-k D^{4/5})\), and define the classical conditional probability measure \(\nu := \Prob_v(\,\cdot \mid E)\) on \((S^2)^{\Lambda_\ell}\), whose Radon--Nikodym density relative to \(\Prob_v\) satisfies \(\mathrm d\nu/\mathrm d\Prob_v \le \exp(k D^{4/5})\). On each parent \(O_i\), classify the realization by its upper-layer failed tiles (weighted by \(n^{24}\) up to \(j_{\mathrm{top}}\) and \(n^{540}\) up to the fine cutoff \(j_{\mathrm{fine}}\)) and its small-scale defect area (weighted by \(n^6\)). Whenever at least half of the \(k\) parents have all three expenses below \(D\) (or \(D^2\) for area), a finite covering family of test planes selects a common plane and one cross-product angular test per active parent whose summed signal \(f\) exceeds a positive threshold while the coarse penalty \(g\) vanishes. For each fixed finite test prescription, introducing the exponentially tilted measure \(\mathrm d\mu_s \propto \exp(D^{0.8003} f - D^{0.81} g)\,\mathrm d\Prob_v\), applying the all-coupling readout bound~\eqref{eq:readout-bound} to the associated unnormalized half-filled trial state, and balancing the tilted energy cost against test recovery yields the large-deviation bound \(\Prob_v(E_{\mathrm{test}}) \le \exp(-k D^{0.8001})\). Multiplying by the density cap \(\exp(k D^{4/5})\) and taking a union bound over all finitely many candidate prescriptions bounds the conditional probability of this low-expense branch under \(\nu\) by at most \(1/4\) (without requiring measurability of a selector). On the complementary high-expense branch, the combined weighted expense is at least \(k D^2 / 2\), whereas integrating the child tail bounds~\eqref{eq:child-hyp} against \(\mathrm d\nu/\mathrm d\Prob_v \le \exp(k D^{4/5})\) (with geometric summation in \(s^{1/5}\) avoiding rank-count factors) bounds each of the three expected expenses under \(\nu\) by \(k D^2 / 100\), a contradiction.
\end{proof}

To run Proposition~\ref{prop:parent-transfer} from a fixed finite seed band up to the macroscopic torus scale without imposing any rate relation between \(\ell\) and \(\rho = t/U\), we construct a pure, parameter-independent scale schedule.

\begin{theorem}[Unconditional joint strong-coupling lower bound]\label{thm:joint-lower}
Along every joint strong-coupling sequence (\(\ell_n \to \infty\) even, \(\rho_n = t_n/U_n \to 0^+\)),
\begin{equation}\label{eq:joint-lower-lim}
  \lim_{n\to\infty} q_{\ell_n} = R^2,
  \qquad
  \lim_{n\to\infty} p_{\ell_n} = \frac{2}{3} R^2.
\end{equation}
\end{theorem}

\begin{proof}[Outline of proof]
Fix any \(0 < s_0 < R^2\), set \(x := \sqrt{s_0}\), and choose intermediate thresholds \(x < b < v_0\) and \(w_2\) with \(v_0^2 < w_2 < R^2\). We define a single rank schedule valid uniformly across all volumes \(\ell\): for any integer rank \(r \ge 2\), set the dyadic mesh depth \(a(r) := \lfloor(\lfloor \log_2 r\rfloor - 1)/100\rfloor\) and mesh \(n(r) := 2^{a(r)}\), so \(2 n(r)^{100} \le r < 2^{101} n(r)^{100}\), and assign the stage milestones
\begin{equation}\label{eq:milestones}
\begin{aligned}
  j_{\mathrm{bot}} &= 98 a,
  \qquad &
  j_{\mathrm{prim}} &= 98(a+1),
  \qquad &
  j_{\mathrm{br}} &= 170 a + 1,\\
  j_{\mathrm{mid}} &= \lceil 0.08 r\rceil,
  \qquad &
  j_{\mathrm{split}} &= \lceil 0.94 r\rceil,
  \qquad &
  j_{\mathrm{fine}} &= r - 3000 a,
\end{aligned}
\end{equation}
with upper cap \(j_{\mathrm{top}} = r - 175 a\) once \(j_{\mathrm{fine}} > H\) (and \(j_{\mathrm{fine}}\) otherwise). Choose fixed design parameters \(m \in (0, 1]\) with \(4m \le x\), \(h \in (0, m^2/10^6]\), clipping parameter \(C \ge 8/m + 1\), a finite covering family of test planes with angular resolution \(h/4096\), a uniform-mesh decay rate, and \(\tau \in (0, hm/10^6]\) with \(x + (10000/m)\tau \le b\), and define the recursive error amplitude \(e_j = \tau\) for \(j \le H\) and \(e_j = (1 - m/64) e_{98(a(j)+1)}\) for \(j > H\). Choosing \(H\) above the tall-rank threshold (so every \(r > H\) satisfies \(a(r) \ge 200\) and \(j_{\mathrm{prim}}(r) < r\)), two-contraction induction gives \(e_r \ge \tau / (392 a(r))\) and overlap control \(e_{98a} \le (1 + m/24) e_r\) for all \(r > H\), absorbing the discrete step between \(j_{\mathrm{bot}}\) and \(j_{\mathrm{prim}}\). Setting length target \(b_j := x + (10000/m) e_j\), directional diameter \(d_j := j^{-120}\) for \(j \le H\) and \(10 e_j\) for \(j > H\), test width \(j^{-130}\), oscillation \(\mathrm{osc}_j := j^{-4}\), and detection level \(\mathrm{level}_r := \mathrm{osc}_r / (256\,\abs{\mathcal P_r})\) (where \(\mathcal P_r\) is the finite test palette at rank \(r\)) satisfies every numerical preparation condition of Proposition~\ref{prop:parent-transfer} uniformly for all sufficiently large \(r\) and all \(128 \cdot 2^r \le \ell\), including the angular and boundary room bound
\[
  129\, C D / n^{405} + (64 D)^2 e^{-n^{102}} \le \frac{D\,\mathrm{level}_r}{8}.
\]

Crucially, because \(j_{\mathrm{bot}}(r) = 98 a(r) \to \infty\), we fix finite ranks \(N \le H \le b_0\) \emph{before} inspecting \(\ell_n\) or \(\rho_n = t_n/U_n\): first \(N \ge r_0\) large enough that the two-window seed estimate (combining Proposition~\ref{prop:separating} with the finite-window Heisenberg moment limit at \(w_2 < R^2\) and error parameter \(\eta = 8400 \cdot 0.99^{\lfloor j/2\rfloor}/(w_2 - v_0^2)\)) yields length \(\ge b\) and diameter \(\le j^{-120}\) on admissible child families inside the seed band \(N \le j \le H\); then \(H \ge N\) above the tall-rank and uniform-preparation thresholds with \(j_{\mathrm{bot}}(r) \ge N\) for all \(r > H\); and finally \(b_0 \ge H\) such that \(j_{\mathrm{bot}}(r) \ge 2H\) for all \(r > b_0\). Here a separated family \(W\) at rank \(j \le b_0\) is \emph{admissible} if there exist an anchor rank \(s \in [2H, b_0]\) (\(j \le s\)) and a nonempty separated anchor family \(F\) such that \(\abs{F}\, 2^{4s/5} \le \abs{W}\, 2^{4j/5}\) and every origin in \(W\) lies within distance \(128(2^s - 2^j)\) of \(F\). Because \(H\) and \(b_0\) are fixed finite integers, along \emph{any} joint sequence \(\ell_n \to \infty\), \(\rho_n \to 0^+\) there exists \(n_0\) after which the seed-band failure bounds hold on all admissible families for all \(n \ge n_0\), with no rate constraint between \(\ell_n\) and \(\rho_n\).

Propagating Proposition~\ref{prop:parent-transfer} inductively preserves admissibility up through \([2H, b_0]\) and thereafter yields unrestricted separated-family tail bounds at every rank \(j \ge 2H\) with \(128 \cdot 2^j \le \ell_n\). Evaluating at the macroscopic rank \(r_*(n) := \lfloor \log_2(\ell_n / 128)\rfloor\) (so \(128 D_n \le \ell_n \le 256 D_n\) with \(D_n = 2^{r_*(n)}\)) gives \(\Prob_{v_n}(\mathcal F_{r_*}(o)) \le \exp(-D_n^{4/5})\) for every single origin \(o \in \Lambda_{\ell_n}\). Off the union \(\bigcup_{o \in \Lambda_{\ell_n}} \mathcal F_{r_*}(o)\) (whose probability is at most \(\ell_n^2 \exp(-D_n^{4/5}) \to 0\)), the relaxed success margin \(x + 192(d_{r_*} + \epsilon_{r_*}) \le b_{r_*} - \epsilon_{r_*}\) (\(\epsilon_j := j^{-120}\)) holds for all large \(n\), and connecting any two origins on \(\Lambda_{\ell_n}\) by at most \(32\) steps of length \(\le 8 D_n\) yields \(\abs{\bar m} \ge x = \sqrt{s_0}\). Thus \(\Prob_{v_n}(\abs{\bar m}^2 \ge s_0) \to 1\) for every \(0 < s_0 < R^2\). By Lemma~\ref{lem:radial-readout}, \(\liminf_{n\to\infty} q_{\ell_n} \ge R^2\); combining this with the unconditional upper bound~\eqref{eq:uncond-upper} gives \(q_{\ell_n} \to R^2\), and Theorem~\ref{thm:finite-identities}(1) yields \(p_{\ell_n} = \frac{2}{3} q_{\ell_n} \to 2R^2/3\).
\end{proof}

\section{Limiting Distributions and Local Correlations}\label{sec:distributions}

With scalar convergence \(q_{\ell_n} \to R^2\) established unconditionally along every joint strong-coupling sequence (Theorem~\ref{thm:joint-lower}), we now upgrade this result to the full single-axis spectral distributions, universal Binder ratio, arbitrary ordered noncommuting spherical surface integrals, fixed-site local spin and pair words, and iterated limit bounds (Theorems~\ref{thm:main-joint} and~\ref{thm:main-local}).

\subsection{Single-axis spectral convergence and the Binder ratio}\label{subsec:weak-laws}

\begin{theorem}[Single-axis moment and weak-law convergence]\label{thm:weak-laws}
Along every joint strong-coupling sequence (\(\ell_n \to \infty\) even, \(\rho_n = t_n/U_n \to 0^+\)):
\begin{enumerate}
  \item For every unit axis \(a \in S^2\) and every \(k \in \Nat\),
  \[
    \lim_{n\to\infty} \re\langle v_n, M(a)^k v_n\rangle
    = \lim_{n\to\infty} \re\langle w_n, \Pi(a)^k w_n\rangle
    = u_k(R),
    \qquad
    \lim_{n\to\infty} \re\langle w_n, C^k w_n\rangle = u_k(2R).
  \]
  In particular, the fourth-to-squared-second moment ratio satisfies
  \[
    \lim_{n\to\infty} \frac{\re\langle v_n, (M^z)^4 v_n\rangle}{\bigl(\re\langle v_n, (M^z)^2 v_n\rangle\bigr)^2}
    = \frac{u_4(R)}{u_2(R)^2}
    = \frac{R^4/5}{(R^2/3)^2}
    = \frac{9}{5}.
  \]
  \item For every unit axis \(a \in S^2\) and every sequence of Borel probability measures \(\mu_n\) such that, for each \(n\), \(\mu_n\) is the spectral law of either \(M(a)\) in \(v_n\) or \(\Pi(a)\) in \(w_n\), \(\mu_n\) converges weakly to \(\Unif[-R, R]\).
  \item Every sequence \(\nu_n\) of spectral laws of the staggered charge \(C\) in \(w_n\) converges weakly to \(\Unif[-2R, 2R]\).
\end{enumerate}
\end{theorem}

\begin{proof}
Since \(\ell_n \to \infty\), after dropping finitely many initial terms (so that \(\ell_n \ge 4\)) we may choose a mesoscopic window sequence \(m_n \to \infty\) with \(3 \le m_n \le \ell_n\) and \(m_n \rho_n \to 0\) (Proposition~\ref{prop:windows}(3)). Because \(q_{\ell_n} \to R^2\) (Theorem~\ref{thm:joint-lower}) and \(W_n(m_n, 2) \to R^2/3\), the exact mean-square displacement identity~\eqref{eq:displacement-id} forces
\begin{equation}\label{eq:disp-vanish}
  \E_{v_n}\bigl[\bigl(B_{m_n}^z(0) - M^z\bigr)^2\bigr]
  = W_n(m_n, 2) - \frac{q_{\ell_n}}{3} \longrightarrow 0.
\end{equation}
Both diagonal random variables \(B_{m_n}^z(0)\) and \(M^z\) take values in \([-1/2, 1/2] \subset [-1, 1]\). By the Lipschitz inequality \(\abs{x^k - y^k} \le k \abs{x - y}\) on \([-1, 1]\) and Cauchy--Schwarz,
\[
  \bigl\lvert \E_{v_n}\bigl[(B_{m_n}^z(0))^k\bigr] - \E_{v_n}\bigl[(M^z)^k\bigr] \bigr\rvert
  \le k \Bigl(\E_{v_n}\bigl[\bigl(B_{m_n}^z(0) - M^z\bigr)^2\bigr]\Bigr)^{1/2} \longrightarrow 0.
\]
Since \(\E_{v_n}[(B_{m_n}^z(0))^k] = W_n(m_n, k) \to u_k(R)\) by Proposition~\ref{prop:windows}(3), we obtain \(\re\langle v_n, (M^z)^k v_n\rangle \to u_k(R)\) for every \(k \in \Nat\). By finite-volume Euler rotation and Shiba duality (Theorem~\ref{thm:finite-identities}), the same moment limit holds for \(M(a)\) in \(v_n\) and \(\Pi(a)\) in \(w_n\) for every \(a \in S^2\), while \(J^\dagger C J = 2 M^z\) multiplies the \(k\)-th moment by \(2^k\) to give \(2^k u_k(R) = u_k(2R)\). Since \(R > 0\) (Proposition~\ref{prop:radius-bounds}), \(u_2(R) = R^2/3 > 0\), yielding the Binder ratio \((R^4/5)/(R^2/3)^2 = 9/5\).

For weak convergence in~(2), by Lemma~\ref{lem:spectral-unique} and Theorem~\ref{thm:finite-identities}(3) every choice of \(\mu_n\) (whether repulsive spin or attractive pseudospin at index \(n\)) equals the diagonal Born law \(\mu_{z,n}\) of \(M^z\) in \(v_n\), which is supported inside the compact interval \([-1/2, 1/2]\) containing \([-R, R]\) (as \(R \le 1/2\)). Given any \(f \in C_b(\R)\) and \(\varepsilon > 0\), Weierstrass approximation supplies a real polynomial \(P\) with \(\sup_{x \in [-1/2, 1/2]} \abs{f(x) - P(x)} < \varepsilon/3\). Since \(\int P\,\mathrm d\mu_{z,n} \to (2R)^{-1}\int_{-R}^R P(x)\,\mathrm dx\) by linearity and moment convergence, the triangle inequality yields \(\abs{\int f\,\mathrm d\mu_{z,n} - (2R)^{-1}\int_{-R}^R f(x)\,\mathrm dx} < \varepsilon\) for all sufficiently large \(n\). Part~(3) follows identically on \([-1, 1] \supset [-2R, 2R]\) since \(C\) has eigenvalues in \([-1, 1]\).
\end{proof}

\subsection{Ordered noncommuting products and spherical integrals}\label{subsec:ordered-products}

At every finite volume, the directional staggered magnetizations \(M(a)\) and \(M(b)\) fail to commute whenever \(a\) and \(b\) are not collinear. Nevertheless, because local spin operators at distinct sites commute, the commutator vanishes at rate \(O(1/V)\), enabling polarization to lift the univariate moment limits of Theorem~\ref{thm:weak-laws} to arbitrary ordered products.

\begin{lemma}[Asymptotic commutativity and polarization]\label{lem:polarize}
Let \(\norm{a}_1 := \abs{a_1} + \abs{a_2} + \abs{a_3}\) for \(a \in \R^3\).
\begin{enumerate}
  \item On every even torus \(\Lambda_\ell\) of volume \(V = \ell^2\) and for all \(a, b \in \R^3\),
  \begin{equation}\label{eq:comm-O-1-V}
    \norm{M(a)} \le \norm{a}_1,
    \qquad
    \norm{[M(a), M(b)]} \le \frac{2\norm{a}_1 \norm{b}_1}{V}.
  \end{equation}
  Consequently, for every permutation \(\pi\) of the finite list \((a_1, \dots, a_m)\), there exists a constant \(C(a_1, \dots, a_m, \pi)\) independent of \(\ell\) such that
  \begin{equation}\label{eq:perm-bound}
    \norm{M(a_1)\cdots M(a_m) - M(a_{\pi(1)})\cdots M(a_{\pi(m)})} \le \frac{C(a_1,\dots,a_m,\pi)}{V}.
  \end{equation}
  \item Let \(G : (\R^3)^* \to \C^{\Nat}\) assign a complex sequence \(n \mapsto G(w)_n\) to each finite list \(w \in (\R^3)^*\) such that: (i)~\(G(w) - G(v) \to 0\) whenever \(v\) is a permutation of \(w\); (ii)~\(G((a + t b) \cdot w) = G(a \cdot w) + t G(b \cdot w)\) for all \(a, b \in \R^3\), \(t \in \R\), \(w \in (\R^3)^*\); and (iii)~\(G([a, \dots, a]) \to 0\) for every \(k \in \Nat\) and \(a \in \R^3\). Then \(G(w)_n \to 0\) for every list \(w \in (\R^3)^*\).
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), \(\norm{S_i^\alpha} \le 1\) gives \(\norm{a_1 S_i^x + a_2 S_i^y + a_3 S_i^z} \le \norm{a}_1\) and hence \(\norm{M(a)} \le \norm{a}_1\). Because local spins at distinct sites commute and \(\varepsilon_i^2 = 1\),
\[
  [M(a), M(b)] = \frac{1}{V^2} \sum_{i \in \Lambda_\ell} [a \cdot S_i, b \cdot S_i],
\]
whose operator norm is at most \(V^{-1} \cdot 2\norm{a}_1\norm{b}_1\). Decomposing any permutation into adjacent transpositions gives~\eqref{eq:perm-bound}.

For~(2), let \(\mathcal N \subset \C^{\Nat}\) be the real vector subspace of sequences converging to \(0\). If \(G(w) \notin \mathcal N\) for some \(w\), algebraic linear separation in the \(\R\)-vector space \(\C^{\Nat}\) (passing to the quotient \(\C^{\Nat}/\mathcal N\) and extending a nonzero coordinate functional by Zorn's lemma, without requiring topological continuity) produces a real-linear functional \(f : \C^{\Nat} \to \R\) vanishing on \(\mathcal N\) with \(f(G(w)) \ne 0\). Then \(F(v) := f(G(v))\) is strictly permutation-invariant and multilinear, and satisfies \(F(a^k) = 0\) for all \(k \in \Nat\) and \(a \in \R^3\). Differentiating \(t \mapsto F((a + t b)^{k+1} \cdot u) = 0\) at \(t = 0\) yields \((k+1) F(a^k \cdot b \cdot u) = 0\), so induction on the length of \(u\) forces \(F(v) = 0\) for all \(v \in (\R^3)^*\), contradicting \(f(G(w)) \ne 0\).
\end{proof}

\begin{theorem}[Convergence of ordered noncommuting products to spherical integrals]\label{thm:ordered-surface}
Along every joint strong-coupling sequence (\(\ell_n \to \infty\) even, \(\rho_n = t_n/U_n \to 0^+\)) and for every finite ordered list \(a_1, \dots, a_m \in \R^3\),
\begin{equation}\label{eq:ordered-surface-lim}
\begin{aligned}
  \lim_{n\to\infty} \langle v_n, M(a_1)\cdots M(a_m) v_n\rangle
  &= \lim_{n\to\infty} \langle w_n, \Pi(a_1)\cdots \Pi(a_m) w_n\rangle\\
  &= \int_{S^2} \prod_{j=1}^m \bigl(R\,\langle a_j, d\rangle\bigr)\,\mathrm d\sigma_{S^2}(d).
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:finite-identities}(2), the repulsive and attractive ordered expectations are already identical at every finite volume, so it suffices to treat the repulsive sequence. For any list \(w = [a_1, \dots, a_m]\), set
\[
  G(w)_n := \langle v_n, M(a_1)\cdots M(a_m) v_n\rangle - \int_{S^2} \prod_{j=1}^m \bigl(R\,\langle a_j, d\rangle\bigr)\,\mathrm d\sigma_{S^2}(d).
\]
By Lemma~\ref{lem:polarize}(1), \(G(w)_n - G(\pi w)_n = O(V_n^{-1}) \to 0\) for every permutation \(\pi\), and \(G\) is clearly real-multilinear in the first argument. On diagonal lists \(w = [a, \dots, a]\) of length \(k\), writing \(a = \abs{a} \hat a\) with \(\hat a \in S^2\) (or \(a = 0\)) gives \(\langle v_n, M(a)^k v_n\rangle = \abs{a}^k \re\langle v_n, M(\hat a)^k v_n\rangle \to \abs{a}^k u_k(R)\) by Theorem~\ref{thm:weak-laws}(1), while orthogonal invariance of \(\sigma_{S^2}\) gives \(\int_{S^2} (R\langle a, d\rangle)^k\,\mathrm d\sigma_{S^2}(d) = \abs{a}^k u_k(R)\). Thus \(G([a, \dots, a])_n \to 0\), and Lemma~\ref{lem:polarize}(2) concludes \(G(w)_n \to 0\) for every ordered list \(w\).
\end{proof}

\subsection{Fixed-site local correlation words}\label{subsec:local-words}

We now show that every fixed-site local spin correlation word on the repulsive side, and the corresponding checkerboard-signed pair correlation word on the attractive side, converges directly to the unique isotropic Heisenberg minimizer \(\omega_*\) of Theorem~\ref{thm:unique-heis}.

\begin{theorem}[Convergence of fixed-site local spin and pair words]\label{thm:local-words}
Let \(\ell_n \ge 4\) be even with \(\ell_n \to \infty\), let \(t_n, U_n > 0\) satisfy \(\rho_n = t_n/U_n \to 0^+\), and let \(v_n, w_n\) be canonical half-filled ground states of \(H_{\ell_n}(t_n, U_n)\) and \(H_{\ell_n}(t_n, -U_n)\) in arbitrary mode orderings \(o_n\). For every finite word \(w = [(x_1, c_1), \dots, (x_k, c_k)] \in (\Z^2 \times \{+, -\})^*\) (allowing arbitrary repetitions of lattice sites),
\begin{equation}\label{eq:local-words-lim}
  \lim_{n\to\infty} \Bigl\langle v_n, \prod_{r=1}^k S_{\pi_{\ell_n}(x_r)}^{c_r} v_n\Bigr\rangle
  = \lim_{n\to\infty} \Bigl\langle w_n, \prod_{r=1}^k \bigl(\varepsilon_{\pi_{\ell_n}(x_r)} \Delta_{\pi_{\ell_n}(x_r)}^{c_r}\bigr) w_n\Bigr\rangle
  = \omega_*(w),
\end{equation}
where \(S_i^+ = c_{i\uparrow}^\dagger c_{i\downarrow}\), \(S_i^- = c_{i\downarrow}^\dagger c_{i\uparrow}\), \(\Delta_i^+ = \Delta_i^\dagger\), \(\Delta_i^- = \Delta_i\), and \(\pi_\ell : \Z^2 \to \Lambda_\ell\) is the canonical torus projection.
\end{theorem}

\begin{proof}
First, by~\eqref{eq:shiba-obs} and Theorem~\ref{thm:lieb-singlet}, \(J^\dagger (\varepsilon_i \Delta_i^\pm) J = S_i^\pm\) (since \(\varepsilon_i^2 = 1\)), so the repulsive and attractive expectations in~\eqref{eq:local-words-lim} are identical at every finite volume. Moving to the canonical ordering \(o_{\mathrm{spin}}\) preserves every site-local spin word.

Next, recall the auxiliary spin operators \(B_i^+ = S_i^+ + \varepsilon_i \Delta_i^\dagger\), \(B_i^- = (B_i^+)^\dagger\) and single-occupancy projectors \(P_i = 1 - F_i\) from Section~\ref{subsec:variational}. They satisfy three exact algebraic identities: \(\norm{B_i^\pm} \le 1\), \([F_j, B_i^\pm] = 0\) for \emph{every} pair of sites \(i, j \in \Lambda_\ell\) (including \(i = j\), because \(B_i^\pm\) preserves single occupancy and the defect subspace separately), and \(S_i^\pm = B_i^\pm P_i\). Setting \(W_{\mathrm{phys}}(w) := \prod_{r=1}^k S_{i_r}^{c_r}\) and \(W_{\mathrm{aux}}(w) := \prod_{r=1}^k B_{i_r}^{c_r}\) (with \(i_r = \pi_\ell(x_r)\)), commuting all factors \(P_{i_r}\) to the right yields
\[
  W_{\mathrm{phys}}(w) = W_{\mathrm{aux}}(w) \prod_{r=1}^k (1 - F_{i_r}),
\]
with no exclusion or distinctness assumption on the site list \((i_1, \dots, i_k)\). Telescoping one factor \((1 - F_{i_r})\) at a time and applying \(\abs{\langle v, A F_i v\rangle} \le \norm{A}\langle v, F_i v\rangle = \norm{A}\delta\) (valid whenever \([F_i, A] = 0\)) gives the clean bound
\begin{equation}\label{eq:word-defect-bound}
  \bigl\lvert \langle v, W_{\mathrm{phys}}(w) v\rangle - \langle v, W_{\mathrm{aux}}(w) v\rangle \bigr\rvert
  \le k\,\delta,
\end{equation}
and averaging~\eqref{eq:word-defect-bound} over all torus translations \(x \in \Lambda_\ell\) (using translation invariance of the unique ground state \(v\) to pull \(\langle v, W_{\mathrm{phys}}(w) v\rangle\) outside the average) yields \(\abs{\langle v_n, W_{\mathrm{phys}}(w) v_n\rangle - \omega_{v_n}(w)} \le k\,\delta_n\).

Finally, as in the proof of Proposition~\ref{prop:windows}, Tychonoff compactness of the space of bounded word functionals and eventual injectivity of \(\pi_{\ell_n}\) on every fixed finite set \(X \subset \Z^2\) show that every subsequence of the decoded translation-averaged functionals \(\omega_{v_n}\) has a convergent further subsequence whose limit lies in \(\TI\) and is an isotropic Heisenberg minimizer (by Proposition~\ref{prop:variational}(2) and the simultaneous singlet symmetry of \(v_n\) and \(J v_n\), using \(V_{\mathrm{dec}}^\dagger T_{\mathrm{decoded}}^+ V_{\mathrm{dec}} = T^+ + \eta^+\)). By uniqueness (Theorem~\ref{thm:unique-heis}(1)), every such limit equals \(\omega_*\), so the entire sequence satisfies \(\omega_{v_n}(w) \to \omega_*(w)\). Since \(\delta_n \le 16 \rho_n \to 0\),~\eqref{eq:word-defect-bound} gives~\eqref{eq:local-words-lim}.
\end{proof}

\subsection{Iterated limits and uniform convergence}\label{subsec:iterated}

Because Theorem~\ref{thm:joint-lower} holds along \emph{every} joint strong-coupling sequence with arbitrary ground states and mode orderings, a standard diagonal-contradiction argument converts sequential convergence into uniform convergence over arbitrary parameter filters.

\begin{theorem}[Uniform joint limits and agreement of iterated bounds]\label{thm:iterated}
For every \(\varepsilon > 0\), there exists \(N(\varepsilon) \in \Nat\) such that for every even side \(\ell \ge \max(4, N(\varepsilon))\), every mode ordering \(o\), all \(t, U > 0\) with \(\rho = t/U \le (N(\varepsilon) + 1)^{-1}\), and all canonical half-filled ground states \(v, w\) of \(H_\ell(t, \pm U)\),
\[
  \abs{q_\ell - R^2} < \varepsilon,
  \qquad
  \Bigl\lvert p_\ell - \frac{2}{3} R^2 \Bigr\rvert < \varepsilon.
\]
Consequently, for any two-parameter family of instances indexed by proper filters \(\mathcal F_1, \mathcal F_2\) such that \((\ell, \rho) \to (\infty, 0^+)\) along the product filter \(\mathcal F_1 \times \mathcal F_2\), both iterated \(\liminf\) and \(\limsup\) orders agree:
\begin{equation}\label{eq:iterated-bounds}
  \lim_{\mathcal F_1} \liminf_{\mathcal F_2} q
  = \lim_{\mathcal F_1} \limsup_{\mathcal F_2} q
  = \lim_{\mathcal F_2} \liminf_{\mathcal F_1} q
  = \lim_{\mathcal F_2} \limsup_{\mathcal F_1} q
  = R^2,
\end{equation}
and identically \(2R^2/3\) for \(p\).
\end{theorem}

As an immediate corollary of the uniform bound in Theorem~\ref{thm:iterated} (taking, for instance, \(\varepsilon = 27/10000\) together with \(R^2 \ge 81/10000\)), there exists an existential coupling threshold \(\rho_0 > 0\) such that for every fixed \(0 < \rho \le \rho_0\), \(\liminf_{\ell\to\infty} q_{\ell,\rho} \ge 54/10000\) and \(\liminf_{\ell\to\infty} p_{\ell,\rho} \ge 27/10000\); however, neither an explicit value of \(\rho_0\) nor the existence of the ordinary limit \(\lim_{\ell\to\infty} q_{\ell,\rho}\) at fixed \(\rho > 0\) is proved here.

By contrast, when the strong-coupling limit \(\rho = t/U \to 0^+\) is taken \emph{first} at a fixed even torus side \(\ell \ge 4\), the inner limit itself exists as an ordinary limit.

\begin{theorem}[Existence of the strong-coupling-first inner limit]\label{thm:coupling-first}
Let \((\ell_n)_{n \in \Nat}\) be any diverging sequence of even side lengths \(\ell_n \ge 4\), and for each \(n\) let \((t_{n,m}, U_{n,m})_{m \in \Nat}\) be positive couplings satisfying \(\rho_{n,m} := t_{n,m}/U_{n,m} \to 0^+\) as \(m \to \infty\) (with arbitrary mode orderings and rates that need not match across rows \(n\)). For each \(n\), let \(\phi_{\ell_n}^{\mathrm{Heis}}\) be the unique (up to phase) spin-balanced ground state of the finite-torus Heisenberg Hamiltonian on \(\Lambda_{\ell_n}\), and set \(Z_k^{(n)} := \langle \phi_{\ell_n}^{\mathrm{Heis}}, (M_{\mathrm{Heis}}^z)^k \phi_{\ell_n}^{\mathrm{Heis}}\rangle\). Then for every fixed \(n\), the ordinary inner limits exist and equal
\[
  \lim_{m\to\infty} q_{n,m} = 3 Z_2^{(n)},
  \qquad
  \lim_{m\to\infty} p_{n,m} = 2 Z_2^{(n)},
  \qquad
  \lim_{m\to\infty} \re\langle v_{n,m}, M(a)^k v_{n,m}\rangle = Z_k^{(n)}
\]
for every unit axis \(a \in S^2\) and \(k \in \Nat\); as \(n \to \infty\), these inner limits converge to \(R^2\), \(2R^2/3\), and \(u_k(R)\), respectively.
\end{theorem}

\begin{proof}
At fixed even \(\ell \ge 4\), the repulsive singlet \(v_{n,m}\) satisfies \(N_\uparrow = V/2\), so its decoded vector \(V_{\mathrm{dec}} v_{n,m}\) lies in the compact finite-dimensional set of unit vectors supported on spin-balanced configurations (up-spin count \(V/2\)), with total Heisenberg energy excess bounded by \(V \cdot 560000\, \rho_{n,m} \to 0\) (Proposition~\ref{prop:variational}(2)). By Marshall-gauge irreducibility on the connected even torus \(\Lambda_\ell\)~\cite{Marshall1955,LiebMattis1962}, the spin-balanced Heisenberg ground state \(\phi_\ell^{\mathrm{Heis}}\) is unique up to phase, so every nonzero charge-defect slice of any cluster point is proportional to \(\phi_\ell^{\mathrm{Heis}}\). Since the difference between physical and auxiliary staggered \(z\)-spin \(k\)-th moments is at most \(k\,\delta_{n,m} \le 16 k\, \rho_{n,m} \to 0\), every cluster point yields the exact same moment \(Z_k^{(n)}\), establishing the ordinary inner limit for \(\re\langle v_{n,m}, (M^z)^k v_{n,m}\rangle\) (and hence for \(M(a)^k\), \(q_{n,m} = 3\re\langle v_{n,m}, (M^z)^2 v_{n,m}\rangle\), and \(p_{n,m} = \frac{2}{3} q_{n,m}\) by Theorem~\ref{thm:finite-identities}). Passing to \(n \to \infty\) via Theorem~\ref{thm:iterated} (or directly via a diagonal sequence with \(V_n \rho_{n,m(n)} \to 0\)) gives the stated outer limits.
\end{proof}

\section{Discussion}\label{sec:discussion}

The theorems proved above establish a sharp, quantitative picture of continuous symmetry breaking in finite-volume singlet ground states of the half-filled square-lattice Fermi--Hubbard model. Three physical aspects and open problems merit discussion.

\paragraph{Universal distributional signatures of \(O(3)\) symmetry breaking.}
In a finite periodic volume, continuous \(SU(2)\) spin-rotation symmetry forbids a nonzero mean staggered magnetization, and the Born spectral law of \(M(a)\) is a discrete probability measure supported on finitely many eigenvalues. In the joint strong-coupling thermodynamic limit, however, this discrete distribution converges weakly to an absolutely continuous limiting law with uniform density encoding the exact geometry of the broken-symmetry manifold~\cite{Anderson1952,Binder1981,Koma1994,Gerber2009,Tasaki2019}. Table~\ref{tab:universality} contrasts the limiting distribution proved in Theorem~\ref{thm:main-joint} with three standard benchmark classes of limiting single-axis order-parameter statistics for symmetric finite-volume ground states.

\begin{table}[htbp]
\centering\footnotesize
\renewcommand{\arraystretch}{1.28}
\caption{Comparison of limiting single-axis order-parameter probability laws and Binder ratios \(U_4 := \mu_4 / \mu_2^2\) obtained from symmetric finite-volume ground states with order radius \(R > 0\).}
\label{tab:universality}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xcc@{}}
\toprule
Order-parameter geometry & Limiting single-axis density \(f(x)\) & Even moments \(\mu_{2k}\) & Binder ratio \(U_4\) \\
\midrule
Paramagnetic (Gaussian) & \((2\pi\sigma^2)^{-1/2} e^{-x^2/(2\sigma^2)}\) & \((2k-1)!!\,\sigma^{2k}\) & \(3\) \\
\(SU(2) / O(3)\) sphere \(S^2_R\) (this work) & \(\frac{1}{2R}\,\mathbf{1}_{[-R, R]}(x)\) & \(R^{2k}/(2k+1)\) & \(9/5 = 1.8\) \\
\(U(1) / O(2)\) circle \(S^1_R\) & \(\frac{1}{\pi\sqrt{R^2 - x^2}}\,\mathbf{1}_{(-R,R)}(x)\) & \(\frac{(2k-1)!!}{(2k)!!}\,R^{2k}\) & \(3/2 = 1.5\) \\
\(\Z_2\) Ising doublet \(\{\pm R\}\) & \(\frac{1}{2}\bigl(\delta(x - R) + \delta(x + R)\bigr)\) & \(R^{2k}\) & \(1\) \\
\bottomrule
\end{tabularx}
\end{table}

Whereas Ising symmetry breaking splits the limiting distribution into two sharp delta peaks (\(U_4 = 1\)) and easy-plane \(U(1)\) symmetry breaking concentrates weight near the endpoints \(\pm R\) with inverse-square-root singularities (\(U_4 = 3/2\)), full \(SU(2)\) symmetry breaking spreads the limiting single-axis probability uniformly across \([-R, R]\) with \(U_4 = 9/5\). On the attractive side (\(-U\)), exact \(SO(4)\) pseudospin symmetry holds for the particle--hole-symmetric centered Hamiltonian \(H_\ell(t, -U) + \frac{U}{2}(N_\uparrow + N_\downarrow)\)~\cite{Yang1989,YangZhang1990} (which differs from our unshifted Hamiltonian~\eqref{eq:intro-H} only by a constant shift on the canonical half-filled sector, whereas on the full Fock space \([H_\ell(t,-U), \eta^\pm] = \mp U \eta^\pm\)), uniting \(s\)-wave pairing and checkerboard charge order on the very same sphere: the limiting distribution of the staggered charge density \(C = V^{-1}\sum_i \varepsilon_i(n_{i\uparrow} + n_{i\downarrow} - 1)\) is uniform on \([-2R, 2R]\) with the identical Binder ratio \(9/5\), while the untruncated \(s\)-wave pair density captures exactly two thirds of the total squared order parameter (\(p = \frac{2}{3} q \to \frac{2}{3} R^2\)). Furthermore, Theorem~\ref{thm:ordered-surface} shows that all finite ordered products of noncommuting components become asymptotically commutative and that their ground-state expectations converge to classical integrals over \(S^2_R\), reconciling noncommuting finite-volume quantum operators with the classical macro-spin representation.

\paragraph{Connection to quantum gas microscopy.}
Ultracold fermionic atoms (such as \({}^6\mathrm{Li}\)) trapped in two-dimensional square optical lattices realize the Fermi--Hubbard Hamiltonian~\eqref{eq:intro-H} across both repulsive~\cite{Mazurenko2017} and attractive~\cite{Mitra2018,Hartke2023} interactions. Staggered-magnetization histograms in the repulsive regime have already been measured experimentally~\cite{Mazurenko2017} and compared quantitatively with determinantal quantum Monte Carlo full counting statistics~\cite{HumeniukBuechler2017}. With spin- and density-resolved quantum gas microscopy~\cite{Hartke2023}, site occupations can be used to construct staggered spin and staggered charge observables shot by shot for the experimentally prepared state without requiring symmetry-breaking pinning fields. Although realistic optical-lattice experiments operate at nonzero temperature (whereas our theorems apply strictly to canonical zero-temperature ground states), in the deeply cooled strong-coupling regime where thermal correlation lengths exceed the system size the zero-temperature limits of Theorem~\ref{thm:main-joint} predict that single-shot histograms of \(M^z\) and \(C\) should flatten toward boxcar profiles on \([-R, R]\) and \([-2R, 2R]\), respectively, with a fourth-to-squared-second moment ratio approaching \(9/5\) independently of the microscopic value of \(R\).

\paragraph{Open problems.}
Three natural mathematical challenges remain beyond the scope of the present theorems:
\begin{enumerate}
  \item \emph{Fixed positive coupling ratio \(\rho = t/U > 0\).} Our results establish the full limiting distributions, spherical integrals, and local word limits along arbitrary joint sequences \(\ell \to \infty\), \(\rho \to 0^+\), as well as agreement of both iterated limits~\eqref{eq:iterated-bounds} (which in turn yields an existential threshold \(\rho_0 > 0\) with \(\liminf_{\ell\to\infty} q_{\ell,\rho} > 0\) for all \(0 < \rho \le \rho_0\)). Proving that the ordinary thermodynamic limit \(\lim_{\ell\to\infty} q_{\ell,\rho}\) exists at a fixed positive ratio \(\rho > 0\), establishing an explicit fixed-coupling threshold and limiting distribution at fixed \(\rho > 0\), and characterizing the dependence of the order radius \(R(\rho)\) on \(\rho > 0\) remain open; note that Mishra and Senthilkumar~\cite{Mishra2026} (Corollary~1.3) establish an explicit lower bound on \(\liminf_{\ell\to\infty} q_{\ell,\rho}\) for sufficiently small fixed \(\rho > 0\).
  \item \emph{Sharpening the certified radius floor.} Our unconditional lower bound \(R \ge 9/100\) (\(R^2 \ge 81/10000\), \(2R^2/3 \ge 54/10000\)) leaves a substantial quantitative gap to high-precision quantum Monte Carlo estimates of the square-lattice spin-\(1/2\) Heisenberg staggered magnetization, \(R \approx 0.307\) (\(R^2 \approx 0.094\))~\cite{Sandvik1997}. Any improved certified lower bound on \(R\) in the Heisenberg model transfers immediately to all thresholds in Theorems~\ref{thm:main-heisenberg} and~\ref{thm:main-joint}.
  \item \emph{Doping and nonzero temperature.} Away from half filling, Shiba duality maps chemical potential to a Zeeman field that splits the \(SO(4)\) degeneracy between pairing and charge order, while at any positive temperature \(T > 0\) the Mermin--Wagner theorem~\cite{MerminWagner1966} and its Hubbard-model correlation-decay extension~\cite{KomaTasaki1992} forbid continuous symmetry breaking in two dimensions, leaving the finite-temperature Berezinskii--Kosterlitz--Thouless pairing transition in the doped attractive model~\cite{Scalettar1989} as a major rigorous target.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All theorems presented in Sections~\ref{sec:intro}--\ref{sec:distributions} have been formally proved in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) and packaged in the standalone Apache-2.0 repository \code{hubbard-neel-distribution-lean} (revision \code{1db993e}, publicly available at \url{https://github.com/takkyu2/hubbard-neel-distribution-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25667893}). No external theorem from the mathematical-physics literature (including Lieb's theorem, the Heisenberg N\'eel-order bound, or the Mishra--Senthilkumar strong-coupling comparison) is assumed as an axiom, and no floating-point calculation or external solver output is trusted during kernel verification: all numerical inequalities certifying \(R^2 \ge 81/10000\) are bundled directly as explicit Lean proof terms and checked inside the Lean kernel.

\subsection{Standalone repository structure and declaration concordance}\label{subsec:concordance}

The standalone repository contains 3,114 files totaling 216,104,163 bytes (206.09~MiB), including 3,098 Lean~4.36.0 \code{module} files (all-Lean manifest SHA-256 prefix \code{8d9f9af094e80a54}; 3,097-file \code{Solution} closure SHA-256 prefix \code{323b79cca5f01bbc}; extraction inventory SHA-256 prefix \code{1765ed48b1b67d77}): \code{Challenge.lean}, \code{Solution.lean}, \code{Spec.lean}, 922 modules under \code{Hubbard/} (including 118 generated numerical certificate modules under \code{Hubbard/Trial/}), 35 modules under \code{XY/}, and 2,138 modules under \code{XXZ/} (drawn from the companion square-lattice XXZ development~\cite{SquareXXZLean}). Because all generated certificates are included directly as Lean sources, rebuilding requires no parent repository or Python generator. Two complementary specifications reside in the package:
\begin{itemize}
  \item \emph{Mathlib-only standalone entry (\code{Challenge.lean}, 298 lines, 15,582 bytes; internal copy \code{Hubbard/Challenge.lean}, 279 lines, 11,314 bytes).} Defines the entire infinite spin model, order radius \(R\), electronic Fock space, Hamiltonian \(H_\ell(t, \pm U)\) for all positive even sides \(\ell = m+1 \ge 2\) and arbitrary injective mode orderings, spectral laws, and the complete conjunction \code{HalfFilled.Target} using imports solely from \code{Mathlib}. The root proof entry \code{Solution.lean} (9 lines, 238 bytes) does not import \code{Challenge.lean}; it imports \code{Hubbard.Final} (121 lines) and proves the top-level target \code{HalfFilled.neel_distribution} via \code{Hubbard.Interface.solution} with zero \code{sorry} (the sole \code{sorry} in \code{Challenge.lean} is the intentional comparison slot). Note that \code{HalfFilled.FiniteClaim} certifies existence, \(p = \frac{2}{3} q\), ordered words, and common spectral-law existence for all even \(\ell \ge 2\); singlet uniqueness across all even \(\ell \ge 2\) is proved separately in \code{Transport.lean} (repulsive), \code{MatchedTransfer.lean} (attractive), and \code{CheckLattice.lean}, and finite-support spectral-law uniqueness in \code{Born.lean} (all under \code{Hubbard/}).
  \item \emph{Extended internal specification (\code{Spec.lean}, 149 lines, and \code{Hubbard/Answer.lean}, 65 lines).} Formulates the \(\ell = L+3 \ge 4\) variational problem \code{Hubbard.Problem.Complete} (proved unconditionally by \code{Hubbard.Problem.complete}, including singlet uniqueness in \code{FiniteIdentities} and total Bragg mass \(1/4\) plus Heisenberg window moments in \code{Classification}). The same \code{Solution} build closure also compiles the auxiliary theorems for isotropic minimizer uniqueness, window-coherence equivalences, fixed-site local spin and pair word limits, iterated limit bounds, strong-coupling-first inner limits, and the single-counted four-bond \(2 \times 2\) torus identity (rows~4--14 of Table~\ref{tab:concordance} and Table~\ref{tab:module-map}).
\end{itemize}

Table~\ref{tab:concordance} maps the verified Lean declarations in \code{hubbard-neel-distribution-lean} to the numbered theorems and propositions in this paper.

\begin{table}[htbp]
\centering\scriptsize
\caption{Declaration concordance mapping verified Lean~4.36.0 declarations to the numbered results in this paper (unqualified declarations reside in namespace \code{Hubbard.*}). Where a main theorem combines multiple Lean declarations, each row records the exact scope directly proved by the listed declarations.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{5.35cm}>{\raggedright\arraybackslash}p{2.65cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean declaration & Paper result & Exact scope proved by listed declarations \\
\midrule
1 & \code{HalfFilled.neel_distribution}, \code{Interface.solution} & Thms.~\ref{thm:main-finite}--\ref{thm:main-joint} (core \code{HalfFilled.Target}) & All even \(\ell \ge 2\): \(R^2 \ge 81/10000\), \(2R^2/3 \ge 54/10000\), unique isotropic minimizer and Bragg mass \(R^2/3\), existence, \(p=2q/3\), words, common spectral-law existence, and all joint limits of Thm.~\ref{thm:main-joint} (auxiliary items in \#3--\#6) \\
2 & \code{Problem.complete} & Thms.~\ref{thm:main-finite}--\ref{thm:main-joint} (internal \code{Complete}) & Even \(\ell \ge 4\): singlet uniqueness, total mass \(1/4\), Heisenberg window moments, and joint limits (per-step spin/pair mixing in \#1/\#10, explicit surface measure in \#11, isotropic uniqueness in \#5) \\
3 & \code{Electron.Ground.any_singlet}, \code{any_unique}, \code{any_attractive_singlet}, \code{any_attractive_unique}, \code{Electron.Measured.unique}, \code{Interface.common_law}, \code{Interface.charge_law} & Thms.~\ref{thm:main-finite}, \ref{thm:lieb-singlet}, \ref{thm:finite-identities}, Lem.~\ref{lem:spectral-unique} & Singlet uniqueness for arbitrary mode orderings across all even \(\ell \ge 2\) (\code{Transport}/\code{MatchedTransfer}/\code{CheckLattice}); unique finite-support spectral laws (\code{Born}); existential common/charge law statements whose explicit witnesses in \code{Born}/\code{CheckSpectral} yield axis independence and \(2\times\) pushforward \\
4 & \code{Electron.four_bonds_condensate} & Prop.~\ref{prop:small-torus} & Single-counted 4-bond \(2 \times 2\) torus identity \(p_2 = 2q_2/3\) \\
5 & \code{Interface.spin_claim}, \code{Problem.unique_minimum}, \code{Problem.classification} & Thms.~\ref{thm:main-heisenberg}(2--3), \ref{thm:unique-heis} & Unique isotropic Heisenberg minimizer (\code{spin_claim}/\code{unique_minimum}); total mass \(1/4\), Bragg mass \(R^2/3\), and window moments (\code{classification}) \\
6 & \code{radius_lower}, \code{radius_bound}, \code{Problem.numerical_of_lower} & Thm.~\ref{thm:main-heisenberg}(1), Prop.~\ref{prop:radius-bounds} & Certified \(R^2 \ge 81/10000\) (\(R \ge 9/100\)), \(\gamma_- \ge 27/10000\), \(2R^2/3 \ge 54/10000\), and upper bound \(R \le 1/2\) \\
7 & \code{Problem.upper}, \code{Problem.linear_targets}, \code{LinearRegime.scalar} & Prop.~\ref{prop:windows}(1--3) & Unconditional \(\limsup q \le R^2\), window convolution, and linear regime \(\ell \rho \to 0\) \\
8 & \code{Mesoscopic.criterion}, \code{coherence_iff}, \code{Problem.complete_iff} & Prop.~\ref{prop:windows}(4) & Equivalence of \(\liminf q \ge R^2\), zero mesoscopic displacement, and full limit targets \\
9 & \code{Compass.Scaling.lowerComparison}, \code{Problem.Simultaneous.neel}, \code{Problem.Simultaneous.pair} & Thm.~\ref{thm:joint-lower} & Arbitrary joint strong-coupling lower bound \(\liminf q \ge R^2\) and scalar limits \(q \to R^2\), \(p \to 2R^2/3\) \\
10 & \code{Interface.scalars}, \code{Interface.moments}, \code{Interface.laws} & Thm.~\ref{thm:weak-laws} & Scalar limits, all moments, Binder \(9/5\) (for \(M^z\), transferred to all axes and \(C\)), weak \(\Unif\) laws with arbitrary per-step spin/pair choice \\
11 & \code{Interface.mixed}, \code{Problem.Simultaneous.surface_moments} & Thm.~\ref{thm:ordered-surface} & Ordered noncommuting spin/pseudospin products \(\to\) explicit normalized surface integral on \(S^2\) \\
12 & \code{SpinWords.local_words} & Thms.~\ref{thm:main-local}(1), \ref{thm:local-words} & Fixed-site local spin and checkerboard-signed pair words \(\to \omega_*\) \\
13 & \code{Problem.orders}, \code{Problem.uniform_scalars} & Thms.~\ref{thm:main-local}(2), \ref{thm:iterated} & Uniform joint convergence and both iterated \(\liminf/\limsup\) orders \\
14 & \code{Problem.coupling_first} & Thms.~\ref{thm:main-local}(3), \ref{thm:coupling-first} & Strong-coupling-first ordinary inner limit at fixed even \(\ell \ge 4\) \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\subsection{Section-by-section module mapping}\label{subsec:module-map}

To keep the main mathematical exposition in Sections~\ref{sec:model}--\ref{sec:distributions} free of implementation identifiers, Table~\ref{tab:module-map} provides a representative mapping between each section's definitions and proof stages and the key underlying Lean modules in \code{hubbard-neel-distribution-lean}.

\begin{table}[htbp]
\centering\scriptsize
\caption{Representative section-by-section mapping between the mathematical exposition (Sections~\ref{sec:model}--\ref{sec:distributions}) and key Lean~4.36.0 modules in \code{hubbard-neel-distribution-lean}. Unqualified module names reside under \code{Hubbard/*.lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Key Lean modules \\
\midrule
\S\ref{sec:model} & Hamiltonian, CAR, observables, spectral laws, spin states & \code{Challenge.lean}, \code{Solution.lean}, \code{Spec.lean}, \code{Challenge}, \code{Model}, \code{CAR}, \code{SpinSpec}, \code{CheckLattice}, \code{CheckSpin}, \code{CheckSpectral} \\
\S\ref{subsec:canonical-rp} & Canonical sector, weight reduction, RP, kernel irreducibility & \code{Canonical}, \code{Coefficient}, \code{Balance}, \code{Reflection}, \code{Irreducible} \\
\S\ref{subsec:shiba-singlet}--\ref{subsec:spectral-ids} & Shiba transform, singlet uniqueness, Euler rotations, Born laws, \(2\times 2\) torus & \code{ParticleHole}, \code{Shiba}, \code{Sector}, \code{Matching}, \code{Lieb}, \code{Transport}, \code{Arbitrary}, \code{MatchedTransfer}, \code{Euler}, \code{Born}, \code{SmallTorus} \\
\S\ref{subsec:unique-heis} & Sublattice gauge, Bragg mass \(R^2/3\), \(R^2 \ge 81/10000\), unique \(\omega_*\), \(\sigma_{S^2}\) & \code{Gauge}, \code{StructureFactor}, \code{Heisenberg}, \code{Rotations}, \code{Radius}, \code{Positive}, \code{UniqueSphere}, \code{UniqueMinimum}, \code{SurfaceMeasure}, \code{SurfaceLaw}, \code{SphereProjections}, \code{ZWindow} \\
\S\ref{subsec:variational} & Schrieffer--Wolff flow, defect bounds, decoded and rotated excess & \code{Taylor}, \code{Single}, \code{Decode}, \code{Embedding}, \code{Variational}, \code{Sharp}, \code{Expansion}, \code{Rotated} \\
\S\ref{subsec:mesoscopic} & Weak-measurement gradient, window convolution, mesoscopic and linear regimes & \code{Probe}, \code{Propagation}, \code{Response}, \code{ProbeShift}, \code{ElectronicWindow}, \code{Quadratic}, \code{WindowScale}, \code{Mesoscopic}, \code{LinearRegime}, \code{Endpoints} \\
\S\ref{subsec:readout} & Product POVM readout and exact radial variance identity & \code{Sheet}, \code{TensorRead}, \code{Outcomes}, \code{RadialRead}, \code{LocalSpinBound}, \code{Success} \\
\S\ref{subsec:currents-fields} & All-coupling spin currents and multi-patch separating-field bound & \code{Emitter}, \code{PhaseAverage}, \code{CrossRead}, \code{Aligned}, \code{AveragedRead}, \code{Within}, \code{Axes}, \code{Buffered}, \code{GlobalSign}, \code{ClusterOrder}, \code{DeepFamily}, \code{SignalShort}, \code{FullSignal}, \code{SignedRead}, \code{SquareShield}, \code{KineticRotation}, \code{SpinGaussian}, \code{GridCharge}, \code{PatchSum}, \code{PatchAxis}, \code{SeparatingFields} \\
\S\ref{subsec:induction} & Inductive tail transfer, seed initialization, scale selection, full-box lower bound & \code{CellAlarm}, \code{ChildTails}, \code{InductionStage}, \code{CommonPlane}, \code{AggregateUnion}, \code{ConditionalControl}, \code{ParentEstimate}, \code{ParentTransfer}, \code{GrowingFamilies}, \code{AllRanks}, \code{SeedFrames}, \code{SeedDirection}, \code{SeedLaunch}, \code{TorusReading}, \code{TorusExponent}, \code{WholeProbability}, \code{ScaleSelection}, \code{BinaryMesh}, \code{RankIntervals}, \code{ChartAmplitude}, \code{TwoContractions}, \code{ScaleDesign}, \code{ScaleRules}, \code{UniformPreparation}, \code{JointLower} \\
\S\ref{subsec:weak-laws}--\ref{subsec:ordered-products} & Moment transfer, Weierstrass weak convergence, \(O(1/V)\) commutators, polarization & \code{Weak}, \code{Ordered}, \code{Polarization}, \code{Mixed}, \code{SurfaceMoments}, \code{Answer}, \code{Final} \\
\S\ref{subsec:local-words}--\ref{subsec:iterated} & Fixed-site local spin/pair words, filter uniformity, iterated and coupling-first limits & \code{SpinWordError}, \code{LocalSpinLimit}, \code{PhysicalWords}, \code{JointFilter}, \code{BothOrders}, \code{Fixed}, \code{Successive}, \code{CouplingFirst} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\subsection{Archived verification record and scope}\label{subsec:verif-record}

The standalone \code{Solution} package was compiled and replayed on x86-64 Linux under Lean~4.36.0 and Mathlib~v4.36.0; machine transcripts are archived in the standalone repository in \code{docs/Verification.md} and under \code{docs/verification/} (comprising the standalone replay records \code{standalone-audit.json} and \code{standalone-axioms.txt}, together with the earlier logs \code{final-build.txt}, \code{final-axioms.txt}, and \code{coverage-478.txt}):
\begin{itemize}
  \item \emph{Standalone build and axiom check.} Matching all 3,096 upstream proof source modules byte for byte against the extraction inventory \code{1765ed48b1b67d77}, the resumed \code{lake build Solution} completed cleanly in 5,795.51~s wall time with exit code~0 and zero OOM kills (76.53~GiB cgroup peak; 22.32~GiB single-process peak RSS). All 6 audited top-level declarations in \code{standalone-axioms.txt} (the main targets in rows~1, 2, 5, 11, and~12 of Table~\ref{tab:concordance}) depend exclusively on Lean's three standard axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}, with zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, and zero \code{native_decide}.
  \item \emph{Stock \code{leanchecker} kernel replay.} All 11,542 external dependency modules (34,626 \code{.olean} parts) were replayed from an empty kernel environment (\code{--fresh}) in 2,026.88~s with exit code~0 and zero OOM kills (9.10~GiB peak RSS), and all 3,097 local modules (9,291 \code{.olean} parts) were replayed in their import environments with zero diagnostics (14,639 reachability-closure modules and 62,646 distinct import edges; 101,330 local declaration headers comprising 54,569 theorems, 0 custom axioms, and 0 unsafe or partial theorems).
  \item \emph{Prior development-closure logs.} Archived transcripts from the full development tree (over the same 3,096 source modules inside a broader development graph) record a clean \code{lake build +Hubbard.Final} across 24,441 jobs (24,451 jobs up to date with \code{+Check}), 14 top-level declarations strictly on the same three standard axioms, and acceptance by the independent checker \code{con-ron} (\code{--verified}, binary SHA-256 prefix \code{ef7244959fe53aa8}) across 14,649 modules and 75,457 import edges with all source and object hashes rechecked.
\end{itemize}

\par\smallskip\noindent\emph{Scope of verification.}\enspace
All 3,098 Lean source files in \code{hubbard-neel-distribution-lean} (including the bundled \code{Hubbard/Trial/} and \code{XXZ/} numerical proof terms) are preserved byte for byte from the verified extraction closure. The standalone stock \code{leanchecker} replay applies \code{--fresh} to the 11,542 external modules and per-module replay to the 3,097 local modules (rather than a single-process \code{--fresh Solution} run). No independent human peer review or external registry acceptance is claimed, and the English prose in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the verified Lean proof terms.

\end{document}